\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,tikz}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Complex gravitational equilibria in arbitrary dimension}
\author{GPT 6.3 and Lynx 2.2}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We count the complex equilibria of $N$ point masses in $\mathbb R^d$ under the inverse-square law, allowing all distance signs up to simultaneous reversal. We compute the correction at infinity and interpolate the degree in $N$ and $d$ using a projective volume. For fixed $d\ge2$, we sample the sites independently from a common density. Under mild regularity assumptions, the empirical distribution of the finite equilibria converges almost surely to the law of $C+iRn$. Here $C$ and $R$ are the center and radius of the circumsphere of $d$ independent samples in their affine hyperplane, and $n$ is a random unit normal. For an expanding cloud we also determine the limiting law of the equilibrium paths.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Scatter $N$ equal masses independently and uniformly in a ball in
$\mathbb R^3$. Where are the complex zeros of their gravitational field?

Pick $3$ points independently and uniformly in the same ball.
Draw their circumcircle, with center $C$ and radius $R$, and choose
a unit normal $n$ to their plane by tossing a fair coin.
As $N\to\infty$, the distribution of a uniformly chosen complex zero,
counting all distance sheets, converges to the law of $C+iRn$.

\begin{center}
\begin{tikzpicture}[scale=.76,>=stealth]
 \fill[blue!5] (-3.05,-1.23) to (2.1,-1.23) to (3.05,1.23) to (-2.1,1.23) to (-3.05,-1.23);
 \draw[blue!45!black,thick] (0,0) ellipse (2.1 and .91);
 \coordinate (A) at (-1.78,-.4828);
 \coordinate (B) at (1.91,-.3783);
 \coordinate (D) at (-.79,.8432);
 \filldraw[draw=blue!60!black,fill=blue!12] (A) to (B) to (D) to (A);
 \draw[densely dashed,gray] (0,0) to node[midway,above,black] {$R$} (B);
 \draw[->,magenta,thick] (0,0) to (0,1.96) node[right,black] {$C+iRn$};
 \draw[->,magenta,thick,dashed] (0,0) to (0,-1.96) node[right,black] {$C-iRn$};
 \foreach \p in {A,B,D}{\fill[blue!55!black] (\p) circle(2.7pt);}
 \fill (0,0) circle(2pt) node[left] {$C$};
 \node[left] at (A) {$a_1$};
 \node[right] at (B) {$a_2$};
 \node[above left] at (D) {$a_3$};
 \node[align=left,text width=7.1cm,anchor=west] at (3.7,0)
 {Both $C+iRn$ and $C-iRn$ have zero complex squared distance
 from each vertex. The triangle describes the limit, although neither
 point is an equilibrium of $3$ masses at its vertices.};
\end{tikzpicture}
\end{center}

Maxwell asked how many real equilibria a system of $N$ point charges
can have. For charges of the same sign these are precisely the points
where the gravitational attractions of $N$ masses cancel. Maxwell
proposed the upper bound $(N-1)^2$. Arathoon, Ball and Kvalheim
\cite{ABK} disproved it by finding a system of $5$ charges in space
with at least $24$ nondegenerate equilibria.

Our interest in complex zeros comes from a question about motion.
As the bodies move, $2$ real equilibria can approach each other,
merge and disappear. Can we follow them further by allowing their
coordinates to become complex? If so, how many zeros must we keep
track of, and where do they lie when $N$ is large?

In the planar case, the limit theorem of \cite{plane} gives a simple sampling rule.
Identify the plane with $\mathbb C$ and draw $A$ and $B$ independently
from the limiting distribution of the sites. For a uniformly chosen
complex zero $x=(x_1,x_2)$, the pair $(x_1+ix_2,x_1-ix_2)$ converges
in law to $(A,\bar B)$. In geometric terms, the segment $AB$ plays
the role of the triangle above. Its midpoint gives $C$, half its
length gives $R$, and the order of its endpoints determines the
choice of normal.

\medskip
Let $a_1,\ldots,a_N$ be distinct points of $\mathbb R^d$ with masses
$m_1,\ldots,m_N>0$. We use the inverse-square law in every dimension.
A complex equilibrium consists of a position $x\in\mathbb C^d$ and
distances $r_1,\ldots,r_N$ satisfying
\[
 r_i^2=\sum_{j=1}^d(x_j-a_{ij})^2\ne0,\qquad
 \sum_{i=1}^N\frac{m_i(a_i-x)}{r_i^3}=0 .
\]
We identify solutions that differ only by a simultaneous reversal
of all distance signs. A physical equilibrium has real $x$ and admits a
choice of signs with all $r_i>0$. We count zeros with multiplicity.

\begin{introthm}
For $N\ge2$ and $d\ge1$ put
\[
 D_{N,d}=2^{N-1}(1-N)+
 \sum_{k=1}^{\min(d,N-1)}2^{N-k}3^k\binom{N-1}{k}.
\]
Let $e(m)$ count the sign choices $\varepsilon_i=\pm1$ for which
$\sum_i\varepsilon_i m_i=0$, up to simultaneous reversal.
For fixed positive masses and generic sites there are exactly
$D_{N,d}-e(m)$ finite complex equilibria, all simple.
For any distinct sites this number bounds the total multiplicity
of the isolated finite equilibria. Every physical equilibrium is isolated.
\end{introthm}

In dimension $3$ we have $D_{N,3}=2^{N-4}(N-1)(9N^2-27N+34)$.
For real charges $q_j$, Enciso and Peralta-Salas
\cite[Theorem 1.1]{EPS} obtained the bound
$B_N=2^{N-4}(N-1)(9N^2+9N+10)$ on the number of real equilibria
$x$ at which $\sum_j q_j/|x-a_j|^3\ne0$. We use their quadric
and inverse distances, keeping track of the direction of the field
at infinity. This gives the smaller bound $D_{N,3}$ for the same
set of equilibria. Both bounds have leading term $9N^3 2^{N-4}$.
We include Maxwell's conjectured bound for comparison.
\begin{center}
\begin{tabular}{|c|r|r|r|r|r|r|}
\hline
$N$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$\\ \hline
$(N-1)^2$ & $1$ & $4$ & $9$ & $16$ & $25$ & $36$\\ \hline
$D_{N,3}$ & $4$ & $34$ & $210$ & $992$ & $3920$ & $13728$\\ \hline
$B_N$ & $16$ & $118$ & $570$ & $2240$ & $7760$ & $24672$\\ \hline
\end{tabular}
\end{center}
For $3$ positive charges the table gives $34$ complex equilibria
before the correction at infinity. How many can be physical?
Gabrielov, Novikov, Novikov and Shapiro \cite{GNNS} proved that there
are at most $6$ nondegenerate real equilibria. Moran and Cordella
\cite{MC} obtained the sharp bound $4$, allowing degeneracies and
arbitrary positive Riesz exponents.

How much does the dimension of space matter? For $d\ge N-1$, the
degree stabilizes at $2\cdot5^{N-1}-(N+1)2^{N-1}$. In the direct
count for a simplex, the $5$ comes from quintic equations and the
$N+1$ from the coordinate points of projective space.

Most of the increase occurs near $d=3N/5$. For example, with $101$
bodies the degree reaches $98.5\%$ of its final value in dimension
$70$, although it continues to increase up to dimension $100$.
We express the normalized degree as the volume of a tube in complex
projective space. This allows us to study both transitions for
real values of $N$ and $d$.

What happens as the bodies move? Under the hypotheses of Section 4,
the compactified problem has $D_{N,d}$ zeros throughout the motion,
and each branch has a convergent local Puiseux expansion in time.
Special configurations can behave quite differently. For instance,
$3$ collinear masses in space can have $9$ curves of complex equilibria
in addition to the isolated zeros on their line.

We now return to the random triangle. In dimension $d$ we replace it
by a simplex with $d$ vertices.

\begin{introthm}
Fix $d\ge2$ and sample the sites independently from a probability
measure $\mu$ on a bounded open set $\Omega\subset\mathbb R^d$.
Assume that its density is bounded and has a positive lower bound
on each compact subset of $\Omega$. Let the positive masses be
deterministic, with $\log(\max_i m_i/\min_i m_i)=o(N)$. Then almost
surely, as $N\to\infty$, the empirical distribution of the positions
of the finite complex equilibria converges weakly to
\[
 {\rm law}(C+iR\,n),
\]
where $C$ and $R$ are the center and radius of the circumsphere
of $d$ independent samples from $\mu$ in their affine hyperplane,
and $n$ is chosen uniformly from the $2$ unit normals to that
hyperplane.
\end{introthm}

Thus the masses disappear from the limiting law. The geometry of the
sample explains a sharp difference between dimensions $2$ and $3$.
A segment in a ball has bounded length, whereas a nearly collinear
triangle in the same ball can have an arbitrarily large circumradius.
For every $d\ge3$ we show that $R$ has finite mean and infinite second
moment. When $\mu$ is uniform on the unit ball we obtain
\[
 P(R>t)\sim\frac{d(d-1)(d-2)}{2(d+2)(d^2+2)}\,t^{-2}
 \qquad(t\to\infty).
\]
In dimension $3$ this recovers the constant $3/55$ of
Bak\'o-Szab\'o, Besau and Fodor \cite{BBF}.

Knowing the distribution at each time still leaves open the question
of which zero goes where. For one expanding cloud we can follow
individual zeros and compute the limiting law of their paths.

\begin{introthm}
Fix $d\ge2$ and $T>0$. Put a unit mass at rest at the origin.
Launch $N-1$ satellites of equal mass radially outwards at speed
$\sqrt2$ from independent uniform points on the unit sphere.
Let the bodies move under their mutual gravitational attraction.
Almost surely there are thresholds $\eta_N>0$ depending on the sample
and $T$ with the following property. For any satellite mass
$0<\varepsilon_N<\eta_N$, choose a complex zero uniformly at time $0$
and follow it over $[0,T]$. As $N\to\infty$, its path converges in
law to the random path
\[
 t\mapsto (1+3t/\sqrt2)^{2/3}(C+iR\,n),
\]
where $C,R,n$ are constructed as in Theorem B from $d$ independent
uniform points on the unit sphere. Convergence is in the uniform topology.
\end{introthm}

The paper is organized as follows. Sections 1-3 introduce the distance
sheets and compute the degree of the compactified problem. Section 4
treats continuation in time. Sections 5 and 6 relate the count to the
dimension of space and to the affine span of the sites. Section 7
locates the zeros when one mass dominates. Sections 8-10 establish
the limiting law and compute its density and tail. Section 11 deals
with Newtonian motion. Section 12 concludes with an exact computation
for a tetrahedron and some open questions.

\section{Distances and signs}

Consider $N\ge2$ bodies of masses $m_i>0$ at distinct sites
$a_1,\ldots,a_N\in\mathbb R^d$. We use the inverse-square law in
every dimension. Thus the denominator in each term of the force
field is the cube of the distance, even when $d\ne3$. In the
notation of Gabrielov, Novikov and Shapiro \cite{GNS}, our field is
the gradient of the potential $\sum_i m_i\rho_i^{-\alpha}$ with
$\rho_i=|x-a_i|^2$ and $\alpha=1/2$. Only for $d=3$ is this the
potential obtained, up to a constant factor, from the fundamental
solution of the Laplacian.

To extend the field to $\mathbb C^d$, write
$Q(v)=v\cdot v=\sum_j v_j^2$ and $Q_i(x)=Q(x-a_i)$, using the
complex bilinear dot product. A complex point can have zero squared
distance from a site without coinciding with it.

\begin{defn}
A finite complex equilibrium is a solution of
\[
 x\in\mathbb C^d,\qquad r_i^2=Q_i(x)\ne0,\qquad
 \sum_{i=1}^N\frac{m_i(a_i-x)}{r_i^3}=0
\]
up to simultaneous reversal of all the signs of the $r_i$.
A physical equilibrium has $x$ real and admits a representative
with all $r_i>0$.
\end{defn}

On each sheet the distances are locally holomorphic functions of $x$.
If several equilibria project to the same $x$, we count each of them
with its local algebraic multiplicity. Changing the signs of some
masses amounts to permuting the sheets. Thus replacing nonzero real
charges by their absolute values preserves the total count, although
it can change the set of physical equilibria.

We shall use the scalar $s$ and the vector $B$ defined by
\[
 s=\sum_i\frac{m_i}{r_i^3},\qquad B=\sum_i\frac{m_i a_i}{r_i^3}.
\]
The equilibrium equation becomes $sx=B$. For positive masses and
positive distances, $s>0$ and $x=B/s$ lies in the convex hull of
the sites. Over $\mathbb C$ one must allow $s=B=0$. Dividing by $s$
at the outset would discard the families of equilibria in Section 6.

On the real line, order the sites so that $a_1<\ldots<a_N$.
The physical field increases strictly on each gap $(a_i,a_{i+1})$,
since its derivative is $2\sum_i m_i/|x-a_i|^3$. It tends to
$-\infty$ at the left endpoint and to $+\infty$ at the right.
Outside $[a_1,a_N]$ the field always points towards the sites.
Thus each gap contains exactly one physical zero, which varies
analytically with time if the sites move analytically without
collisions. By interlacing, the empirical distribution functions of
the $N-1$ physical zeros and the $N$ sites differ by at most
$1/(N-1)$. Hence the empirical measures of the zeros and the sites
have the same weak limit whenever the latter converge.

\begin{prop}
On the complex line each sign class gives $2N-2$ zeros on $P^1$
counted with multiplicity, for a total of $2^N(N-1)$. A sign class
contributes a zero at infinity precisely when the signed sum of the
masses vanishes. This zero is simple if the signed first moment is
nonzero.
\end{prop}

\begin{proof}
Write $r_i=\varepsilon_i(x-a_i)$ with $\varepsilon_i=\pm1$.
The equation reduces to $\sum_i\varepsilon_i m_i/(x-a_i)^2=0$.
Its homogeneous numerator is
\[
 \sum_i\varepsilon_i m_i\prod_{j\ne i}(X-a_j Z)^2.
\]
It has degree $2N-2$ and does not vanish at any site. In the chart
$X=1$ the constant term is $\sum_i\varepsilon_i m_i$. When this
vanishes, the coefficient of $Z$ is $2\sum_i\varepsilon_i m_i a_i$.
There are $2^{N-1}$ sign classes.
\end{proof}

In the plane, set $z=x_1+ix_2$, $w=x_1-ix_2$ and
$\alpha_i=a_{i1}+ia_{i2}$. The squared distance then factors as
$Q_i(x)=(z-\alpha_i)(w-\bar\alpha_i)$. Compactifying $z$ and $w$
separately, as in \cite{plane}, gives a product of $2$ projective
lines, or equivalently a smooth quadric surface. The construction
below extends this model to dimensions in which $Q_i$ is irreducible.

\section{A projective model for the field}

The squared distances $Q_i(x)$ all have the same quadratic part
$Q(x)$. By introducing a coordinate for $Q(x)$ we can represent
all these squared distances by linear forms on a quadric. Following Enciso
and Peralta-Salas \cite{EPS}, consider the smooth quadric $\mathcal Q$
and the forms $L_i$ given by
\[
 \mathcal Q=\{[X_0:X:T]\in P^{d+1}\mid X_0T=Q(X)\},\qquad
 L_i=T-2a_i\cdot X+Q(a_i)X_0.
\]
In the affine chart $X_0=1$, the point $[1:x:Q(x)]$ satisfies
$L_i=Q_i(x)$. Introduce projective coordinates
$[y_1:\ldots:y_N]\in P^{N-1}$ for the inverse distances. The
distance equations become
\[
 y_i^2L_i=y_N^2L_N\qquad (i<N).
\]
When $X_0=1$ and the common value is nonzero, we can rescale the
$y_i$ to make this value one. The choice is unique up to simultaneous
sign reversal, and then $r_i=1/y_i$. This identification preserves
local multiplicities, since a nonvanishing holomorphic function
admits a local holomorphic square root.

On the same open set the field equation reads $sx=B$, where
\[
 s=\sum_i m_i y_i^3,\qquad B=\sum_i m_i y_i^3a_i.
\]
At $X_0=0$ the equations $sX=X_0 B$ impose no condition on $B$.
We therefore require $(s,B)$ to lie on the line represented by
$[X_0:X]$. At infinity this retains the condition $B\in\mathbb C X$
whenever $X\ne0$, while still allowing $(s,B)=0$.

The projection to $[X_0:X]$ is undefined only at
$v_\infty=[0:0:1]$, the vertex of the section $X_0=0$.
Let $\widetilde{\mathcal Q}$ be the blowup
of $\mathcal Q$ at this point, or equivalently the closure of the
graph of the projection. Write
\[
 p:\widetilde{\mathcal Q}\to\mathcal Q,\qquad
 \gamma:\widetilde{\mathcal Q}\to P^d
\]
for the projections onto the $2$ factors. Near $v_\infty$ put
$T=1$, so $X_0=Q(X)$. In a chart of the blowup write $X=t v$
with $v_j=1$. Then
\[
 X_0=t^2Q(v),\qquad \gamma=[tQ(v):v].
\]
In particular, $\gamma$ maps $E=p^{-1}(v_\infty)$ isomorphically
onto the hyperplane at infinity of $P^d$. For $d=1$ the blowup
is an isomorphism and $E$ is a single point.

\begin{defn}
On $\widetilde{\mathcal Q}\times P^{N-1}$ impose the distance
equations and require the image of $(s,B)$ in the quotient of
$\mathbb C^{d+1}$ by the line $\gamma$ to vanish. The compact
equilibria are the points of the resulting scheme at which the
common value of the $y_i^2L_i$ is nonzero. We count each isolated
point with its local length.
\end{defn}

We call the real sites admissible for the given positive masses
if every subset of at most $d+1$ sites is affinely independent and
there is no choice of signs $\varepsilon_i=\pm1$ for which both
$\sum_i\varepsilon_i m_i$ and $\sum_i\varepsilon_i m_i a_i$ vanish.
We first identify the points excluded by the definition.

\begin{lem}
For admissible sites the common value of the $y_i^2L_i$ vanishes
at exactly $N$ points of the scheme, one over each site $a_i$.
The point over $a_i$ has inverse distance coordinates $[e_i]$ and
local length $2^{N-1}$.
\end{lem}

\begin{proof}
Put $I=\{i:y_i\ne0\}$. In the affine chart $Q_i(x)=0$ for $i\in I$.
This is impossible for $d+1$ sites. Indeed, subtracting one equation
from the others forces $x$ to be their real circumcenter, whose
distance from each site is positive. Hence the sites indexed by $I$
are affinely independent. If $s=0$, then $B=0$ gives a nontrivial
linear relation among their augmented vectors $(1,a_i)$. Thus $s\ne0$
and $x=B/s$ belongs to their complex affine span. Within that span
the same subtraction again gives a real circumcenter, so $I$ must
be a singleton and $x$ the corresponding site.

At infinity away from $E$, we have $X\ne0$, $Q(X)=0$, $s=0$
and $B\in\mathbb C X$. All the $L_i$ for $i\in I$ vanish, so
$X$ is perpendicular to the complex span $W$ of the differences
$a_i-a_j$ with $i,j\in I$. As $W$ is the complexification of a
real subspace, $W\cap W^\perp=0$. Now $s=0$ implies $B\in W$,
whence $B=0$. But $W$ is proper, so $I$ has at most $d$ elements
and the corresponding sites are affinely independent. This again
contradicts $s=B=0$. On $E$ all $L_i$ equal one in the chart
$T=1$, so the common value cannot vanish there either.

At $x=a_i$ set $y_i=1$ and put $u=(y_j)_{j\ne i}$. The field
equation gives $x=B/s=a_i+O(\|u\|^3)$. Substitution in the distance
equations gives
\[
 Q(a_i-a_j)y_j^2+O(\|u\|^5)=0\qquad(j\ne i).
\]
The initial forms are nonzero multiples of distinct coordinate
squares. They form a regular sequence, so the local length is the
product of their degrees, as in Enciso and Peralta-Salas \cite{EPS}.
\end{proof}

We next show that even when we include all distance signs and the
points at infinity, the intersection is finite.

\begin{prop}
For admissible sites the entire common zero scheme is finite.
\end{prop}

\begin{proof}
A projective curve in the scheme would avoid the isolated points
over the sites. It could not meet any hyperplane $y_i=0$, since
then the common value would vanish. The image of this complete
curve in $P^{N-1}$ would lie in an affine chart and hence be a point.
In particular, the ratios
$[L_1:\ldots:L_N]=[y_1^{-2}:\ldots:y_N^{-2}]$ would be fixed.

If $N\ge d+1$, the $L_i$ have no common zero on $\mathcal Q$.
In the affine chart this follows from the circumcenter argument.
At infinity a common zero would have $X$ perpendicular to all
site differences, forcing $X=0$, whereas $L_i(v_\infty)=1$.
Thus the linear system defines a morphism on $\mathcal Q$ for
which the pullback of the hyperplane class is ample. It contracts
no curve, so the image of our curve under $p$ must be a point.

If $N\le d$, affine independence gives $(s,B)\ne0$, so $\gamma$ is
constant along the curve. This determines $x$ in the affine chart.
At infinity outside $E$ we may choose the representative with
$X=B\ne0$. Some difference $L_i-L_j=-2(a_i-a_j)\cdot B$ is
nonzero. Otherwise $B$ would belong both to the span of the site
differences, since $s=0$, and to its orthogonal complement.
Thus the fixed ratios of the $L_i$ determine their scale and
hence $T$. In either case a curve could only lie over $v_\infty$.

Finally, on $E$ the inverse distances are signs and $s=0$. The
second admissibility condition gives $B\ne0$. Hence $[0:B]$
determines a unique point of $E$ for these signs, ruling out
a curve there as well.
\end{proof}

\section{The count in arbitrary dimension}

Let $H$ and $h$ denote the hyperplane classes pulled back by $p$ and
$\gamma$, and let $Y$ be the hyperplane class of the inverse distance
factor. We use the same letters for their pullbacks to the product.
The distinction between $H$ and $h$ enters the count at the vertex.

\begin{thm}
For $N\ge2$ admissible sites in $\mathbb R^d$, the number of compact
equilibria, with multiplicity, is
\[
 D_{N,d}=2^{N-1}(1-N)
       +\sum_{k=1}^{\min(d,N-1)}2^{N-k}3^k\binom{N-1}{k}
\]
when we identify each choice of distance signs with its simultaneous
reversal.
\end{thm}

\begin{proof}
Let $\mathcal U$ be the rank $d$ quotient bundle on $P^d$ in the
tautological sequence
\[
 0\longrightarrow\mathcal O(-1)\longrightarrow
 \mathcal O^{d+1}\longrightarrow\mathcal U\longrightarrow0.
\]
The field defines a section of $\gamma^*\mathcal U\otimes\mathcal O(3Y)$.
The sequence gives $c_j(\gamma^*\mathcal U)=h^j$. The distance
equations are sections of $\mathcal O(H+2Y)$. These sections and
the field have a finite common zero scheme, and the sum of the
ranks of their bundles equals the dimension of the smooth product.
By the top Chern class formula of Fulton \cite{Fulton}, the length
of the scheme is the integral of the top Chern class of the direct
sum. The formula for tensoring with a line bundle gives this class as
\[
 (H+2Y)^{N-1}\sum_{j=0}^d h^j(3Y)^{d-j}.
\]

The resolved projection is birational, so $\int h^d=1$.
We have $h=H-E$ since the linear forms of the projection vanish
to order one at the vertex. As $H$ restricts trivially to $E$,
\[
 \int H^k h^{d-k}=\int H^d=2\qquad (1\le k\le d).
\]
Extracting the coefficient of $Y^{N-1}$ and integrating on the blowup
therefore gives
\[
 2^{N-1}+\sum_{k=1}^{\min(d,N-1)}
                2^{N-k}3^k\binom{N-1}{k}.
\]
Each of the $N$ sites contributes $2^{N-1}$ to this length.
Subtracting these contributions proves the formula.
\end{proof}

A sign class is balanced if $\sum_i\varepsilon_i m_i=0$, where
opposite sign lists define the same class. Denote the number of
balanced classes by $e(m)$. We now identify the correction needed
for the affine count.

\begin{lem}
For admissible sites the points over $v_\infty$ correspond bijectively
to the $e(m)$ balanced sign classes, and each point is simple.
\end{lem}

\begin{proof}
By Section 2, the inverse distances on $E$ are signs and satisfy
$s=0$. Conversely, for any balanced choice of signs we have
$B\ne0$, and $[0:B]$ determines the unique point of $E$ satisfying
the field equation. In the chart $T=1$, $X=t v$, $v_j=1$, choose
the analytic branches of $L_i^{-1/2}$ that equal one at $t=0$.
Then $y_i=\varepsilon_i L_i^{-1/2}$ solves the projective distance
equations locally. The remaining equations are
\[
 B_l-v_l B_j=0\quad(l\ne j),\qquad s-tQ(v)B_j=0 .
\]
At $t=0$ write $B(0)=\beta v$ with $\beta\ne0$. The Jacobian of
the first $d-1$ equations with respect to the free coordinates $v_l$
is $-\beta I$. In the last equation the derivatives with respect to
these coordinates vanish, while the derivative with respect to $t$ is
\[
 3B(0)\cdot v-Q(v)\beta=2\beta Q(v)\ne0,
\]
since the normalized direction is real and nonzero.
\end{proof}

Here and below, generic real sites are real configurations in a
nonempty Zariski open subset of the complex configuration space.
The masses can be fixed in advance and may all be equal.

\begin{thm}
For any fixed positive masses and generic real sites, there are
$D_{N,d}-e(m)$ finite complex equilibria. All are simple, and the
only compact equilibria at infinity are the balanced points above
the vertex.
\end{thm}

\begin{proof}
We first exclude equilibria at infinity outside $E$ for generic
sites. For $d=1$ there are no points at infinity outside $E$.
For $d\ge2$ they form a locus of dimension $d-1$. Fix such a
point $[0:X:T]$, so that $X\ne0$ and $Q(X)=0$. At a compact
equilibrium the common value of the $y_i^2L_i$ is nonzero.
Normalize it to one and write $q_i=y_i$, so that
\[
 a_i\cdot X=(T-q_i^{-2})/2.
\]
For fixed $X,T$ and complex sites, the $q_i$ thus parametrize a
finite unramified cover of the allowed values of the linear
coordinates $a_i\cdot X$. The equations $s=0$ and
$B\cdot X=0$ become
\[
 \sum_i m_i q_i^3=\sum_i m_i q_i=0.
\]
For $N\ge3$ they have codimension at least $2$. Indeed, eliminating
$q_N$ by the linear equation leaves a nonzero cubic, as seen from
the coefficient of $q_1^2q_2$. For the remaining condition
$B\in\mathbb C X$, there are $d-2$ further independent linear
equations in the free components of the sites. Indeed, varying
one site in $X^\perp$ varies $B$ freely in
$X^\perp/\mathbb C X$. The full incidence has dimension at most
$dN-d+(d-1)=dN-1$, so generic sites avoid it. For $N=2$, the
condition would force $B$ to be both a nonzero multiple of the
site difference and an isotropic vector. This is impossible for
distinct real sites.

To prove that the affine equilibria are simple, we first keep
both choices of the overall sign. The distance cover is unramified
where all $Q_i$ are nonzero. With $x$ fixed, the derivative of
the field with respect to $a_i$ is, up to a nonzero scalar,
\[
 I-3\frac{(x-a_i)(x-a_i)^t}{Q_i(x)}.
\]
This matrix acts by $-2$ on the radial line and by $1$ on its
orthogonal complement. Thus the incidence variety is smooth of
dimension $dN$. We may exclude the closures of the images of all
components that do not dominate the site space. On the remaining
components, generic smoothness in characteristic zero gives reduced
fibers of dimension zero over generic sites. Simultaneous sign
reversal acts freely, so the equilibria remain simple in the
quotient. Intersecting these open sets with the admissible locus
and subtracting the $e(m)$ points over the vertex from the compact
count proves the theorem.
\end{proof}

\section{Continuation in time}

Suppose the masses remain fixed and the real sites move along
analytic paths. For instance, solutions of the Newtonian equations
with the inverse-square force are analytic between collisions.
We also require the sites to remain admissible throughout the
time interval under consideration.

\begin{thm}
For any analytic motion of admissible sites, the compact equilibria
form a finite flat family of degree $D_{N,d}$ locally in complex time.
In local coordinates the branches at any time $t_0$ have
convergent expansions in $(t-t_0)^{1/e}$ for some positive integer
$e$. Every compact equilibrium can be followed continuously along
the real interval of admissibility.
\end{thm}

\begin{proof}
Extend the site paths holomorphically to a small disk about $t_0$.
The projective incidence is proper over this disk and its central
fiber is finite. By upper semicontinuity of fiber dimension and
properness, the map is finite after we shrink the disk. In local
trivializations the scheme is cut out by $d+N-1$ equations in a
smooth space of dimension $d+N$. Every component thus has dimension
one and none lies in a single fiber. This complete intersection has
no embedded components. A local time parameter is a nonzerodivisor,
so the finite module over the local ring of the disk is torsion-free
and hence free.

The points over the sites split off in disjoint neighborhoods.
Indeed, the local calculation in Section 2 remains valid for nearby
complex times, since the squared distances between distinct sites
remain nonzero. At each time the point over a given site accounts
for the full local length $2^{N-1}$ there.
The residual finite family is therefore flat of the stated degree.
On the normalization of each reduced curve branch one has
$t-t_0=\tau^e$ in a local parameter, after absorbing a holomorphic
unit. This gives the expansions. We count each branch with its generic
multiplicity. Continuous choices of the roots on either side of
$t_0$ meet at the central point. Subdividing any compact subinterval
into finitely many such neighborhoods gives the required continuation.
\end{proof}

Can we pass from one equilibrium to any other by moving the sites
around a loop? We first allow the sites to move in $\mathbb C^d$,
keeping their labels and masses fixed. By Section 3, after restricting
the site configurations to a nonempty Zariski open set, the affine
equilibria form a finite unramified cover. We omit the balanced
points at infinity. The proof follows the planar argument in
\cite{plane}, in which one prescribes the force exerted by each body.

\begin{prop}
For $d\ge2$ and $N\ge3$, the monodromy of the affine equilibria
over the space of complex site configurations is transitive, even
before we identify solutions related by simultaneous sign reversal.
\end{prop}

\begin{proof}
Regard the force contributions as variables and write
\[
 p_i=\frac{m_i(a_i-x)}{r_i^3},\qquad \sum_i p_i=0,\qquad
 r_i^4=\frac{m_i^2}{Q(p_i)},\qquad
 a_i=x+\frac{r_i^3}{m_i}p_i .
\]
These relations are reversible. Before taking the quotient, the
incidence variety is therefore the product of $\mathbb C^d$,
with coordinate $x$, and a fourth-root cover of the open set in
$\sum_i p_i=0$ where every $Q(p_i)$ is nonzero. This open set is
connected. For each $i$ we can take a small loop around a smooth
point of $Q(p_i)=0$ lying on none of the other divisors. Indeed,
choose a nonzero null vector for $p_i$ and write $-p_i$ as a sum
of $N-1$ generic vectors with nonzero squares. The projection to $p_i$ is
surjective and linear, so the divisor is smooth there. Such a loop
cycles the $4$ choices of $r_i$ and fixes the others. After transport
to a common base point these loops act transitively on the fiber,
so the cover is connected. The incidence variety is therefore smooth
and connected, hence irreducible. Restricting to the chosen open
set of site configurations preserves irreducibility and hence
connectedness. This proves transitivity over the site space.
\end{proof}

Which permutations can we realize if we restrict the loops to
real Newtonian motions?

\section{Isolation and the dependence on dimension}

Killian \cite{Kil} bounded the number of isolated equilibria in the
plane. For bounds in higher dimensions, see Zolotov \cite{Zol} and
Edelsbrunner, Fillmore and Oliveira \cite{EFO}. In dimension $3$,
Enciso and Peralta-Salas \cite{EPS} proved that charges of one sign
have only finitely many equilibria. For charges of both signs they
proved finiteness on the set $s\ne0$. Their argument uses the orders
of meromorphic functions on a complex curve. For a related use of
complex distances in celestial mechanics, see Albouy and Kaloshin
\cite{AK}.

We extend the argument to all complex distance sheets in arbitrary
dimension. The generic count gives a bound for isolated equilibria
even when the charges have different signs.

\begin{samepage}
\begin{thm}
Let the sites in $\mathbb R^d$ be distinct and the coefficients
$m_i$ be nonzero real numbers. Every finite complex equilibrium
with $s=\sum_i m_i/r_i^3\ne0$ is isolated. The total multiplicity
of all isolated finite equilibria on the distance sheets modulo
simultaneous reversal is at most
\[
 D_{N,d}-e(|m|),\qquad |m|=(|m_1|,\ldots,|m_N|).
\]
In particular, this bounds the number of real equilibria with
$s\ne0$ on the sheet where all distances are positive. For positive
masses this includes every physical equilibrium.
\end{thm}
\end{samepage}

\begin{proof}
Replacing each $r_i$ by $\mathrm{sign}(m_i)r_i$ and each $m_i$
by $|m_i|$ preserves $s$, the field and the local multiplicities.
Thus we may work with positive masses on the full cover.
A positive-dimensional component through a point with $s\ne0$
would give an algebraic curve on which $s$ is not identically zero.
Lift this curve to the distance cover before taking the quotient
by simultaneous sign reversal. Compactifying and normalizing an
irreducible component gives a compact Riemann surface on which the
coordinates of $x$ and the $r_i$ are meromorphic. The identity
$x=B/s$ puts $x$ in the complex affine span of the sites. Moreover,
$x$ cannot be constant, since a fixed position admits only finitely
many choices of distances.

Fix a point of the surface and put $n=\min_i{\rm ord}\,r_i$ and
$J=\{j:{\rm ord}\,r_j>n\}$. We claim that
${\rm ord}\,s\ge-3n$. This is immediate if $J$ is empty.
Otherwise we will find a constant vector $v$ and scalar $c$ with
$v\cdot a_j=c$ for $j\in J$ and ${\rm ord}(v\cdot x-c)\le0$.
Then the claim follows from
\[
 (v\cdot x-c)s=\sum_{i\notin J}(v\cdot a_i-c)m_i/r_i^3 .
\]

First suppose that $x$ has a finite value $x_0$. Then $n\ge0$ and
$Q_j(x_0)=0$ for $j\in J$. If $x_0$ were real, it would equal
$a_j$ for some $j\in J$. The norm of the corresponding field term
would be at least $m_j/|r_j|^2$ and hence unbounded, whereas all
other terms would remain bounded. We may therefore take
$v={\rm Im}\,x_0\ne0$ and $c=v\cdot{\rm Re}\,x_0$.
The imaginary parts of $Q_j(x_0)=0$ give the required relations,
and $v\cdot x_0-c=i|v|^2$.

At a pole write $x=\tau^{-h}(V+O(\tau))$, with $h>0$ and $V\ne0$.
The vector $V$ belongs to the complex direction space of the sites.
This space is nondegenerate, so some difference
$r_i^2-r_j^2=-2(a_i-a_j)\cdot x+Q(a_i)-Q(a_j)$ has order $-h$.
Thus $2n\le-h$. Conversely, if $r_i$ has order $n$ and $j\in J$,
then $r_i^2-r_j^2$ has order $2n$, which is at least $-h$. Hence
$2n=-h$. For $j,k\in J$ the difference $r_j^2-r_k^2$ has order
strictly greater than $-h$, so
we have $V\cdot(a_j-a_k)=0$. Since the sites are real, $v=\bar V$
satisfies $v\cdot a_j=c$ for a common value $c$ on $J$. Moreover,
$v\cdot V=\|V\|^2>0$, so $v\cdot x-c$ has a pole.

The order bound shows that each $r_i^3s$ is holomorphic on the
compact surface and hence constant. These constants are nonzero,
so $x=\sum_i m_i a_i/(r_i^3s)$ is constant as well, a contradiction.

Finally, enclose the isolated finite equilibria in disjoint
neighborhoods and perturb the sites to generic real positions,
keeping the masses fixed. Each equilibrium is an isolated zero of
a square system on a smooth chart, so the total local multiplicity
in each neighborhood is preserved. The generic count of finite
equilibria gives the bound.
\end{proof}

The bound for physical equilibria thus holds even in the presence
of complex curves of zeros. In the first $3$ dimensions we have
\[
 \begin{split}
 D_{N,1}&=2^N(N-1),\\
 D_{N,2}&=2^{N-3}(N-1)(9N-10),\\
 D_{N,3}&=2^{N-4}(N-1)(9N^2-27N+34).
 \end{split}
\]
The table gives the compact counts $D_{N,d}$, including the zeros
at infinity. For example, for $4$ equal masses in generic position
in space, the $3$ balanced sign classes leave $210-3=207$ finite
equilibria.
\begin{center}
\begin{tabular}{|c|r|r|r|r|r|r|}
\hline
$N$ & $d=1$ & $d=2$ & $d=3$ & $d=4$ & $d=5$ & $d=6$\\ \hline
2 & 4 & 4 & 4 & 4 & 4 & 4\\ \hline
3 & 16 & 34 & 34 & 34 & 34 & 34\\ \hline
4 & 48 & 156 & $\mathbf{210}$ & 210 & 210 & 210\\ \hline
5 & 128 & 560 & 992 & 1154 & 1154 & 1154\\ \hline
6 & 320 & 1760 & 3920 & 5540 & 6026 & 6026\\ \hline
7 & 768 & 5088 & 13728 & 23448 & 29280 & 30738\\ \hline
8 & 1792 & 13888 & 44128 & 89488 & 130312 & 150724\\ \hline
\end{tabular}
\end{center}

For fixed $d\ge2$ the leading term of $D_{N,d}$ as $N\to\infty$ is
$2^N(3/2)^d N^d/d!$. There is also a simple transition when both
parameters grow.

\begin{prop}
Let $W$ have the binomial distribution with parameters $N-1$ and $3/5$. Then
\[
 \frac{D_{N,d}}{2\cdot5^{N-1}}=
 P(W\le d)-\frac{N+1}{2}(2/5)^{N-1}.
\]
If $(d-3(N-1)/5)/(\sqrt{6(N-1)}/5)\to u$ in the extended real
line as $N\to\infty$, this ratio tends to the standard normal distribution function
$\Phi(u)$, with the usual conventions at the endpoints.
\end{prop}

\begin{proof}
Include $k=0$ in the binomial sum for $D_{N,d}$ and divide through
by $2\cdot5^{N-1}$. The summands are precisely the probabilities
$P(W=k)$. Apply the central limit theorem and monotonicity.
\end{proof}

For $N=101$ the ratio $D_{N,d}/D_{N,100}$ is already about
$0.538$ at $d=60$ and $0.985$ at $d=70$. The last step, from
$d=99$ to $d=100$, adds $2\cdot3^{100}$ zeros. This is a large
number in absolute terms but a tiny fraction of the total. Why
should a binomial probability enter a problem about gravity?

\subsection*{A projective volume}

The classical identity relating the binomial and beta distribution
functions gives a geometric interpretation of this probability in
the space of coefficients of the force equation. For fixed real sites
put
\[
 A=\begin{pmatrix} 1&\ldots&1\\ a_1&\ldots&a_N\end{pmatrix},
 \qquad E=(\ker A)^\perp\subset\mathbb C^N .
\]
We use the Hermitian inner product and its associated norm. For
$w_i=m_i/r_i^3$ the components of $Aw$ are $s$ and $B$. Thus
$\ker A$ consists of the coefficient vectors for which the scalar
and vector sums both vanish. We will compute the volume of a tube
about the projective space of its orthogonal complement $E$.

\begin{thm}\label{volume}
Suppose the sites have affine rank $\min(d,N-1)$ and let $Z$ be
uniform on the unit sphere of $\mathbb C^N$. With $P_E$ the orthogonal
projection onto $E$, we have
\[
 F(N,d):=\frac{D_{N,d}+(N+1)2^{N-1}}{2\cdot5^{N-1}}
       =P\left(\|P_E Z\|^2\ge\frac35\right).
\]
Equivalently, $F(N,d)$ is the normalized Fubini-Study volume of
the tube of angular radius $\arccos\sqrt{3/5}$ about $P(E)$ in
$P^{N-1}$, using the angle between complex lines as distance.
\end{thm}

\begin{proof}
Put $r=\dim E=\min(d+1,N)$. For $r=N$ both sides equal $1$.
Otherwise, take a standard complex Gaussian vector in an orthonormal
basis adapted to $E$. Dividing it by its norm gives a uniform unit
vector $Z$. Before normalization the squared moduli of the coordinates
are independent exponential variables of mean $1$. Summing over the
first $r$ coordinates and over the remaining $N-r$ gives
\[
 \|P_E Z\|^2=\frac{U}{U+V},\qquad
 U\sim\Gamma(r,1),\quad V\sim\Gamma(N-r,1),
\]
where $U,V$ are independent gamma variables of unit rate. Passing
from $(U,V)$ to $(U+V,U/(U+V))$ gives the beta density with
parameters $r$ and $N-r$ for the second variable. For $0<p<1$ we have
\[
 \frac{\displaystyle\int_p^1 t^{r-1}(1-t)^{N-r-1}\,dt}
      {\displaystyle\int_0^1 t^{r-1}(1-t)^{N-r-1}\,dt}
 =\sum_{j=0}^{r-1}\binom{N-1}{j}p^j(1-p)^{N-1-j}.
\]
Indeed, the derivatives of the summands telescope to the negative
beta density, and both sides vanish at $p=1$. At $p=3/5$ the preceding
binomial formula gives the assertion. Finally the smallest angle
from $[Z]$ to a line in $E$ is $\arccos\|P_E Z\|$, and a uniform
unit vector gives normalized projective volume.
\end{proof}

This volume depends only on the rank of $A$. The random line $[Z]$
serves to compute the volume. We make no assumption about the
distribution of the actual coefficient lines of the equilibria.

\subsection*{Real values of both parameters}

A count is an integer, but a volume can vary continuously. The
preceding computation suggests a particular interpolation. For
real $N\ge2$ and $d\ge1$ put $p=3/5$, $q=2/5$ and set
\[
 F(N,d)=
 \begin{cases}
 \displaystyle\frac{\int_p^1 t^d(1-t)^{N-d-2}\,dt}
                   {\int_0^1 t^d(1-t)^{N-d-2}\,dt},&d<N-1,\\[6pt]
 1,&d\ge N-1 .
 \end{cases}
\]
Then $\mathcal D(N,d)=2\cdot5^{N-1}F(N,d)-(N+1)2^{N-1}$
agrees with $D_{N,d}$ at integer values of $N$ and $d$. This
extends the degree formula to real parameters. How to interpret
the bodies and their equilibria for such parameters remains open.

\begin{prop}\label{threshold}
The function $F$ is continuous and is real analytic on either side
of $d=N-1$. For fixed $N>2$ and $\varepsilon\downarrow0$ we have
\[
 1-F(N,N-1-\varepsilon)=
 \varepsilon\int_0^p\frac{t^{N-1}}{1-t}\,dt+O_N(\varepsilon^2).
\]
In particular, the derivative with respect to $d$ jumps at saturation.
As $N\to\infty$ through real values, we have $F(N,d)\to\Phi(u)$ whenever
\[
 \frac{d-p(N-1)}{\sqrt{pq(N-1)}}\longrightarrow u
\]
for a finite real $u$, where $\Phi$ is the standard normal distribution
function.
\end{prop}

\begin{proof}
For $d<N-1$ both beta parameters are positive. The integrals
depend analytically on the parameters by dominated convergence,
even under small complex perturbations. At $d=N-1-\varepsilon$
the reciprocal of the denominator is
\[
 \frac{\Gamma(N)}{\Gamma(N-\varepsilon)\Gamma(\varepsilon)}
       =\varepsilon+O_N(\varepsilon^2).
\]
The integral over $[0,p]$ is analytic at $\varepsilon=0$.
Multiplying it by the reciprocal above gives the expansion, locally
uniformly in $N$. On the other side of the boundary, $F$ is constant.

For the second assertion take independent gamma variables $U,V$ of
unit rate and shapes $a=d+1$ and $b=N-d-1$, respectively. Under
our scaling both shapes tend to infinity. We have
$F(N,d)=P(qU-pV\ge0)$ and
\[
 E(qU-pV)=d-p(N-1)+q,\qquad
 {\rm Var}(qU-pV)=q^2a+p^2b\sim pqN .
\]
The standardized gamma variable of shape $a$ has moment generating
function $e^{-t\sqrt a}(1-t/\sqrt a)^{-a}$, which tends to
$e^{t^2/2}$ as $a\to\infty$. Independence gives the same normal
limit for $qU-pV$ after standardization. The mean of $qU-pV$ divided
by its standard deviation tends to $u$, which proves the assertion.
\end{proof}

The figure shows the interpolated volumes for $3$ choices of $N$.
We plot $F(N,d)$ against $d/(N-1)$, so all curves reach $1$ at the
same horizontal coordinate. The dot marks the smallest dimension
$d=1$ on the curve for $N=4$.
\begin{center}
\begin{tikzpicture}[x=15.4cm,y=4.7cm,font=\small]
 \fill[blue!4] (1,0) rectangle (1.1,1);
 \foreach \h in {.25,.5,.75,1} \draw[black!14] (.3,\h) to (1.1,\h);
 \draw[black!55,dashed] (.6,0) to (.6,1);
 \draw[black!55,densely dotted] (1,0) to (1,1);
 \draw[black!70] (.3,1.04) to (.3,0) to (1.1,0);
 \foreach \h/\lab in {0/0,.5/0.5,1/1}
    \draw (.3,\h) to (.295,\h) node[left] {$\lab$};
 \foreach \h in {0.3,0.4,0.5,0.6,0.7,0.8,0.9,1,1.1}
    \draw (\h,0) to (\h,-.019) node[below] {$\h$};
 \node[above right] at (.298,1.025) {$F(N,d)$};
 \node[above] at (.6,1.02) {$3/5$};
 \node[above] at (1,1.02) {saturation};
 \node[below] at (.7,-.14) {$d/(N-1)$};
 \foreach \h/\n/\cl in {.41/4/magenta!78!black,.275/16/orange!85!black,.14/96/blue!75!black}{
   \draw[\cl,line width=1.1pt] (.835,\h) to (.88,\h);
   \node[anchor=west] at (.887,\h) {$N=\n$};
 }
\draw[magenta!78!black,line width=1.05pt] plot coordinates {
  (0.33333,0.352000) (0.34000,0.360307) (0.35000,0.372899) (0.36000,0.385638) (0.37000,0.398516) (0.38000,0.411521)
  (0.39000,0.424641) (0.40000,0.437866) (0.41000,0.451183) (0.42000,0.464581) (0.43000,0.478047) (0.44000,0.491568)
  (0.45000,0.505132) (0.46000,0.518726) (0.47000,0.532336) (0.48000,0.545950) (0.49000,0.559553) (0.50000,0.573132)
  (0.51000,0.586675) (0.52000,0.600167) (0.53000,0.613595) (0.54000,0.626945) (0.55000,0.640205) (0.56000,0.653361)
  (0.57000,0.666401) (0.58000,0.679311) (0.59000,0.692079) (0.60000,0.704693) (0.61000,0.717141) (0.62000,0.729411)
  (0.63000,0.741492) (0.64000,0.753373) (0.65000,0.765044) (0.66000,0.776494) (0.67000,0.787714) (0.68000,0.798695)
  (0.69000,0.809428) (0.70000,0.819906) (0.71000,0.830121) (0.72000,0.840065) (0.73000,0.849733) (0.74000,0.859119)
  (0.75000,0.868218) (0.76000,0.877024) (0.77000,0.885535) (0.78000,0.893747) (0.79000,0.901658) (0.80000,0.909265)
  (0.81000,0.916567) (0.82000,0.923563) (0.83000,0.930254) (0.84000,0.936640) (0.85000,0.942722) (0.86000,0.948502)
  (0.87000,0.953981) (0.88000,0.959165) (0.89000,0.964054) (0.90000,0.968655) (0.91000,0.972971) (0.92000,0.977008)
  (0.93000,0.980770) (0.94000,0.984265) (0.95000,0.987498) (0.96000,0.990477) (0.97000,0.993209) (0.98000,0.995702)
  (0.99000,0.997962) (1.00000,1.000000)
};
\draw[orange!85!black,line width=1.05pt] plot coordinates {
  (0.30000,0.018394) (0.31000,0.022237) (0.32000,0.026722) (0.33000,0.031926) (0.34000,0.037925) (0.35000,0.044800)
  (0.36000,0.052630) (0.37000,0.061495) (0.38000,0.071472) (0.39000,0.082633) (0.40000,0.095047) (0.41000,0.108774)
  (0.42000,0.123864) (0.43000,0.140356) (0.44000,0.158279) (0.45000,0.177643) (0.46000,0.198445) (0.47000,0.220665)
  (0.48000,0.244263) (0.49000,0.269182) (0.50000,0.295345) (0.51000,0.322658) (0.52000,0.351005) (0.53000,0.380259)
  (0.54000,0.410273) (0.55000,0.440888) (0.56000,0.471934) (0.57000,0.503232) (0.58000,0.534598) (0.59000,0.565844)
  (0.60000,0.596784) (0.61000,0.627235) (0.62000,0.657021) (0.63000,0.685976) (0.64000,0.713946) (0.65000,0.740793)
  (0.66000,0.766396) (0.67000,0.790653) (0.68000,0.813481) (0.69000,0.834819) (0.70000,0.854628) (0.71000,0.872886)
  (0.72000,0.889595) (0.73000,0.904773) (0.74000,0.918457) (0.75000,0.930699) (0.76000,0.941563) (0.77000,0.951126)
  (0.78000,0.959473) (0.79000,0.966694) (0.80000,0.972886) (0.81000,0.978145) (0.82000,0.982567) (0.83000,0.986249)
  (0.84000,0.989281) (0.85000,0.991749) (0.86000,0.993735) (0.87000,0.995313) (0.88000,0.996549) (0.89000,0.997504)
  (0.90000,0.998230) (0.91000,0.998772) (0.92000,0.999170) (0.93000,0.999455) (0.94000,0.999655) (0.95000,0.999791)
  (0.96000,0.999881) (0.97000,0.999937) (0.98000,0.999971) (0.99000,0.999991) (1.00000,1.000000)
};
\draw[blue!75!black,line width=1.05pt] plot coordinates {
  (0.30000,0.000000) (0.31000,0.000000) (0.32000,0.000000) (0.33000,0.000000) (0.34000,0.000000) (0.35000,0.000001)
  (0.36000,0.000002) (0.37000,0.000005) (0.38000,0.000012) (0.39000,0.000029) (0.40000,0.000065) (0.41000,0.000142)
  (0.42000,0.000297) (0.43000,0.000601) (0.44000,0.001170) (0.45000,0.002200) (0.46000,0.003991) (0.47000,0.006993)
  (0.48000,0.011837) (0.49000,0.019365) (0.50000,0.030630) (0.51000,0.046865) (0.52000,0.069401) (0.53000,0.099524)
  (0.54000,0.138299) (0.55000,0.186355) (0.56000,0.243694) (0.57000,0.309547) (0.58000,0.382331) (0.59000,0.459733)
  (0.60000,0.538906) (0.61000,0.616781) (0.62000,0.690414) (0.63000,0.757313) (0.64000,0.815693) (0.65000,0.864605)
  (0.66000,0.903927) (0.67000,0.934245) (0.68000,0.956648) (0.69000,0.972505) (0.70000,0.983247) (0.71000,0.990206)
  (0.72000,0.994514) (0.73000,0.997060) (0.74000,0.998494) (0.75000,0.999265) (0.76000,0.999658) (0.77000,0.999849)
  (0.78000,0.999936) (0.79000,0.999975) (0.80000,0.999990) (0.81000,0.999997) (0.82000,0.999999) (0.83000,1.000000)
  (0.84000,1.000000) (0.85000,1.000000) (0.86000,1.000000) (0.87000,1.000000) (0.88000,1.000000) (0.89000,1.000000)
  (0.90000,1.000000) (0.91000,1.000000) (0.92000,1.000000) (0.93000,1.000000) (0.94000,1.000000) (0.95000,1.000000)
  (0.96000,1.000000) (0.97000,1.000000) (0.98000,1.000000) (0.99000,1.000000) (1.00000,1.000000)
};
 \fill[magenta!78!black] (.333333,.352) circle (1.55pt);
 \draw[black!65,line width=.95pt] (1,1) to (1.1,1);
\end{tikzpicture}
\end{center}

Thus the rapid increase near $3(N-1)/5$ and the exact saturation at
$N-1$ have different origins. The first is a concentration effect.
Saturation occurs when the site matrix $A$ acquires full column
rank, provided the sites have maximal affine rank. The next section explains what happens to
the equilibria when the affine rank is smaller.

\section{The affine span and the zeros outside it}

Gabrielov, Novikov and Shapiro \cite[Section 2.1]{GNS} studied the
reduction of the real equilibrium problem to the affine span of the
sites. For positive masses every physical equilibrium lies in this
span by the convex hull property. Complex equilibria can lie outside
it. In codimension one, counting these extra zeros will explain the
difference between successive values of the degree.

By a real Euclidean motion we can arrange that the sites span
$\mathbb R^r\times\{0\}$ in $\mathbb R^d$, with $1\le r<d$. We keep the
notation $a_i$ for the first $r$ coordinates of each site. Put $x=(u,v)$ in
$\mathbb C^r\times\mathbb C^{d-r}$, and write $B=(B',0)$. The equations
with all $r_i\ne0$ take the form
\[
 su=B',\qquad sv=0,\qquad
 r_i^2=u\cdot u+v\cdot v-2a_i\cdot u+a_i\cdot a_i,
 \qquad
 (s,B')=\sum_{i=1}^N\frac{m_i}{r_i^3}(1,a_i).
\]
As before, we identify distance lists that differ by a simultaneous
change of sign.

\begin{prop}
If the sites are affinely independent, all complex zeros lie in their
complex affine span, with the same local multiplicities there as in
the ambient space. In particular, for generic data the count stabilizes
at $d=N-1$, with
\[
 D_{N,d}=2\cdot5^{N-1}-(N+1)2^{N-1}
\]
for every $d\ge N-1$.
\end{prop}

\begin{proof}
If $s=0$, then also $B'=0$, giving a nontrivial linear relation
among the $(1,a_i)$. Thus $s$ is a unit in the local ring of any
solution, and the normal equations generate the ideal of $v=0$.
Eliminating $v$ gives precisely the equations in the span. The
stabilized value follows by the binomial theorem.
\end{proof}

\subsection*{A direct count for a simplex}

Why do $5$ and $N+1$ appear in the formula for the stabilized degree?
There is a second way to count the zeros in this range, using only
ordinary projective space. Combining the square in the distance
equation with the cube in the field equation produces polynomials
of degree $5$. The resulting projective space has $N+1$ coordinate
points. The multiplicity at one of these points also accounts for
the correction for balanced masses.

\begin{thm}\label{simplex}
Let $d\ge N-1$. For any fixed positive masses and generic real sites
the number of finite equilibria, counted with multiplicity, is
\[
 2\cdot5^{N-1}-(N+1)2^{N-1}-e(m),
\]
where $e(m)$ counts balanced sign classes. This count can be obtained
by intersecting $N-1$ quintics and a sextic in $P^N$.
\end{thm}

\begin{proof}
We count the intersections directly, independently of the compact
degree computation.
Write $M_{ij}=|a_i-a_j|^2$. In homogeneous coordinates
$[y_1:\ldots:y_N:u]$ put
\[
 w_i=m_i y_i^3,\qquad s=\sum_i w_i,\qquad
 B=\sum_i w_i a_i,\qquad L=Mw .
\]
Here $L_i$ denotes a cubic in the inverse distances. Consider
\[
 \begin{split}
 y_i^2(L_i-u^3)&=y_N^2(L_N-u^3)\qquad (i<N),\\
 F=w^tMw-2su^3&=0 .
 \end{split}
\]
Let $c$ be the common value of the quintics $y_i^2(L_i-u^3)$. When $s\ne0$, set $x=B/s$.
Expanding the squared distances gives
\[
 w^tMw=2s\sum_j w_j Q(a_j)-2Q(B),\qquad
 L_i-\frac{w^tMw}{2s}=s Q_i(x).
\]
Thus on the open set $sc\ne0$ these equations are equivalent to
requiring that all the $y_i^2 Q_i(x)$ have the same nonzero value
and that $u^3=w^tMw/(2s)$. The projective coordinates $[y]$ already
account for simultaneous sign reversal. In the chart $y_N=1$,
adjoining $u$ gives a free module with basis $1,u,u^2$ over the
equilibrium algebra, even where $w^tMw/(2s)$ vanishes. The length
on this open set is therefore $3$ times the desired count.

We first determine the points with $c=0$. Let
$I=\{i:y_i\ne0\}$. If $I$ is empty we obtain the coordinate point $[0:\ldots:0:1]$.
Otherwise $L_i=u^3$ for $i\in I$, so $F=0$ gives $su^3=0$.
If $s=0$, the equalities $L_i=L_j$ imply that $B$ is orthogonal to
all differences of sites in $I$. But $B$ also lies in their span,
a nondegenerate space since the sites are real. Hence $B=0$,
contradicting affine independence. Thus $u=0$, and $x$ lies in
the complex affine span of the sites in $I$ with $Q_i(x)=0$
for all of them. Subtracting the squared distance equations shows that $x$ is
the real circumcenter in this span. The circumradius vanishes only for a singleton. This gives
the $N$ remaining coordinate points.

Next we show that $s=0$ and $c\ne0$ cannot occur for generic sites. For $N=2$,
$w^tMw=2M_{12}w_1w_2\ne0$ would contradict $F=0$. For $N\ge3$
all $y_i$ are nonzero and $L_i=u^3+c y_i^{-2}$. Pairing with $w$
and using $s=F=0$ gives the $2$ conditions
\[
 \sum_i m_i y_i=0,\qquad \sum_i m_i y_i^3=0 .
\]
In projective $y$-space their common zero set has dimension at most $N-3$.
Indeed eliminating $y_N$ by the linear equation leaves a nonzero
mixed cubic term. Normalize $y_N=1$ and allow the $2$ free variables
$u,c$. For each such choice the system
\[
 Mw=u^3\mathbf 1+c(y_i^{-2})_i
\]
imposes $N$ independent linear conditions on symmetric matrices with
zero diagonal. A left annihilator $\alpha$ of the map $M\mapsto Mw$
would satisfy $\alpha_i/w_i+\alpha_j/w_j=0$ for every $i\ne j$,
forcing $\alpha=0$. Thus the exceptional matrices form a set of codimension at least
$N-(N-3+2)=1$. Real simplex distance matrices range over an open
set in this vector space over $\mathbb R$. Indeed, their entries
correspond by an invertible linear change to the Gram matrix
$((M_{iN}+M_{jN}-M_{ij})/2)_{i,j<N}$, which can be any positive
definite matrix. This proves the claim for fixed masses.

We now compute the lengths at the coordinate points. At the coordinate
point corresponding to $a_i$, put $y_i=1$ and subtract the $i$-th
quintic from each of the others.
The lowest homogeneous terms, up to nonzero constants, are
\[
 y_j^2\quad(j\ne i),\qquad
 \sum_{j\ne i} M_{ij}m_j y_j^3-u^3 .
\]
Their only common zero is the origin. They form a regular sequence,
giving length $3\cdot2^{N-1}$ at each site.

At the remaining coordinate point put $u=1$ and use local coordinates
$z_i=y_i\sqrt{1-L_i}$, with square roots equal to $1$ at the origin.
The quintics become $z_i^2=z_N^2$. They give the $2^{N-1}$ lines
$z_i=t\varepsilon_i$ with $\varepsilon_N=1$, each with multiplicity
one. Indeed, the local ring is free over the ring of germs in $z_N$, with the
square-free monomials in the other variables as a basis, and the
generic fiber is reduced. Along such a line put $b_i=m_i\varepsilon_i$.
Expansion gives
\[
 \begin{split}
 w_i&=t^3 b_i+\tfrac32 t^6 b_i(Mb)_i+O(t^9),\\
 F&=-2t^3\sum_i b_i-2t^6 b^tMb+O(t^9).
 \end{split}
\]
For a balanced choice we have
$b^tMb=-2|\sum_i b_i a_i|^2<0$ by affine independence.
Hence the order of $F$ is $6$ on each balanced line and $3$ on
every other line. Adding the orders gives local length
$3(2^{N-1}+e(m))$. Equivalently this sum is the order in $z_N$
of the determinant of multiplication by $F$ on the free module.

We have shown that the intersection meets the hypersurface $s=0$
at just one point and that this point is isolated.
Every projective curve would meet this hypersurface, so the whole
intersection is finite. B\'ezout's theorem gives length
$6\cdot5^{N-1}$. Removing the coordinate points and dividing by $3$
gives
\[
 \frac{6\cdot5^{N-1}-3N2^{N-1}-3(2^{N-1}+e(m))}{3}
 =2\cdot5^{N-1}-(N+1)2^{N-1}-e(m).
 \qedhere
\]
\end{proof}

For $4$ equal masses at the vertices of a generic tetrahedron, the
local length at each site is $24$. The remaining coordinate point
has length $33$ because $3$ of its
$8$ lines are balanced. This gives $(750-96-33)/3=207$ finite
equilibria, recovering the example in Section 5.

\subsection*{When the sites are affinely dependent}

We now assume $N\ge r+2$. Put $p=r+1$, let $L$ be the $N$ by $p$
matrix with rows $(1,-2a_i^t)$, and put $c_i=a_i\cdot a_i$.
We assume every $p$ rows of $L$ and every $p+1$ rows of $[L,c]$
are independent. These are open conditions satisfied by generic
sites in the prescribed span. Geometrically, this means that any
$r+1$ sites are affinely independent and no $r+2$ lie on a sphere.

For $v\ne0$ we have $s=B'=0$. Treat $h=u\cdot u+v\cdot v$ as a new variable.

\begin{samepage}
\begin{lem}
Under the preceding assumptions and for generic positive masses, the
system
\[
 r_i^2=h-2a_i\cdot u+c_i,\qquad r_i\ne0,\qquad
 \sum_{i=1}^N\frac{m_i}{r_i^3}(1,a_i)=0
\]
has exactly
\[
 K_{N,r}=2^{N-p-1}3^p\binom{N-1}{p}
\]
solutions modulo simultaneous sign reversal. They are simple and satisfy
$h\ne u\cdot u$.
\end{lem}
\end{samepage}

\begin{proof}
Use coordinates $[R_1:\ldots:R_N]$ and $[Y_1:\ldots:Y_N]$ on $2$
copies of $P^{N-1}$. In their product impose
\[
 R_iY_i=R_NY_N\quad(i<N),\qquad
 (R_i^2)_i\in{\rm im}[L,c],\qquad
 L^t(m_iY_i^3)_i=0.
\]
This gives $N-1$ equations of bidegree $(1,1)$, $N-p-1$ of
bidegree $(2,0)$ and $p$ of bidegree $(0,3)$. If the common product
$R_iY_i$ were zero, the support of $Y$ would be contained in the
zero coordinates of $(R_i^2)_i$. There are at most $p$ such coordinates
by the assumption on $[L,c]$. The corresponding rows of $L$ are
independent, contradicting the last equation. Thus the projective intersection lies entirely in the affine torus
and is therefore finite.

Let $U,V$ be the $2$ hyperplane classes. The intersection length
is the coefficient of $U^{N-1}V^{N-1}$ in
\[
 (U+V)^{N-1}(2U)^{N-p-1}(3V)^p .
\]
This gives $K_{N,r}$. To return to affine coordinates, write
$R_i^2=h-2a_i\cdot u+c_i t$ in homogeneous parameters $[h:u:t]$.
The parameters are unique by the rank assumption. Over the locus of
nonvanishing coordinates, taking projective square roots is a finite
unramified cover of an open subset of $P^p$, and $[Y]$ is then uniquely
determined. At every such point the mass equations have rank $p$ as
linear equations in $(m_i)$. Thus the incidence with complex nonzero
masses is smooth of dimension $N$. Each of the conditions $t=0$ and $ht=u\cdot u$
reduces its dimension by at least one. Hence generic masses avoid
the images of both loci. Generic smoothness of the projection to mass space
gives simple solutions. These generic conclusions apply to positive
masses since the positive orthant is Zariski dense.

We can now normalize $t=1$. The $2$ possible representatives of $[R]$ differ
by simultaneous sign reversal, so this normalization introduces no
further factor in the count.
\end{proof}

Gabrielov, Novikov and Shapiro \cite[Lemma 2.2]{GNS} described
the rotational orbits of real equilibria outside the affine span.
Here we count the complex quadrics that arise outside the span.
We retain the distances because projecting onto the position
coordinates can identify distinct solutions. All points on these
quadrics have $s=0$, so none is a physical equilibrium for positive
masses.

\begin{thm}
Let the sites satisfy the $2$ independence conditions, with
$N\ge r+2$, and let the positive masses be generic. On the distance cover,
the zeros outside the complex affine span form a disjoint union
of $K_{N,r}$ smooth quadrics
\[
 v\cdot v=h-u\cdot u
\]
in $\mathbb C^{d-r}$, one for each solution of the lemma. The right-hand
side is always nonzero. For $d=r+1$ these quadrics give $2K_{N,r}$ simple additional
zeros. For $d\ge r+2$ each quadric has dimension $d-r-1$.
\end{thm}

\begin{proof}
At any point outside the span some normal coordinate is a unit.
The force equations are therefore equivalent locally to $s=B'=0$.
Adjoin $h$ with its defining relation $h=u\cdot u+v\cdot v$.
By the lemma, the solutions for $(h,u,(r_i)_i)$ are simple and
isolated. For each of them the only remaining equation defines the
displayed quadric. The quadric avoids $v=0$, so its gradient $2v$
never vanishes on it. Conversely, all its points give solutions. A zero in the span with
$s=0$ would give an excluded solution with $h=u\cdot u$, so the
multiplicities in the span are also preserved.
\end{proof}

In codimension one, the number of additional zeros for generic sites
in the span is precisely the increase in the degree,
\[
 D_{N,r+1}-D_{N,r}
   =2^{N-r-1}3^{r+1}\binom{N-1}{r+1}=2K_{N,r}.
\]
For example, $3$ collinear bodies generically have $16$ zeros on the
complex line. Placing the line in a plane adds $18$ isolated zeros,
whereas placing it in space adds $9$ curves. Thus the same physical
arrangement can have a finite complex count in one dimension and an
infinite one in another.

\section{One dominant mass and the limiting spheres}

We can interpret the terms of the degree formula geometrically by
letting one mass dominate all the others. Give the last body unit
mass $m_N=1$. Give each satellite $i<N$ mass $m_i=\varepsilon c_i$,
with $c_i>0$ fixed. We will locate every zero as $\varepsilon\downarrow0$.
Throughout this section the positions are
real and fixed for each $N$. Put $Q(v)=v\cdot v$ with the complex
bilinear scalar product, and $Q_i(x)=Q(x-a_i)$.

Assume that every set of at most $d+1$ sites is affinely independent.
For a set $S$ of $k$ satellites, $2\le k\le d$, let $C_S,R_S$ denote
their circumcenter and circumradius in their affine span. Assume also
that no other satellite lies on the sphere in $\mathbb R^d$ with
center $C_S$ and radius $R_S$. These conditions hold for generic
sites. Indeed, the center is determined by linear equations in the
span, and the condition on each additional satellite excludes only
a proper sphere.

Write $e_S$ for the unit normal to the affine span of $S$ within the
affine span of $S$ and $a_N$, pointing towards $a_N$. The $2$ points
\[
 X_S^\pm=C_S\pm iR_S e_S
\]
are the common zeros of the $Q_i$, $i\in S$, in the complexified
$k$-plane through these sites and $a_N$. In fact, subtracting any one
squared distance from the others first gives the normal line through
$C_S$. The remaining equation on this line is $t^2+R_S^2=0$.
No other $Q_j$ vanishes there. For a satellite $j\notin S$, the real part of
$Q_j(X_S^\pm)$ is $|C_S-a_j|^2-R_S^2\ne0$. For $j=N$, the imaginary
part is nonzero because $a_N$ lies outside the affine span of $S$.

\begin{thm}\label{dominant}
For all sufficiently small $\varepsilon>0$ every complex equilibrium
is simple. Modulo simultaneous sign reversal, $4\cdot2^{N-2}$ branches
converge to each satellite. For each subset $S$ as above there are
\[
 3^k\,2^{N-1-k}
\]
branches converging to each of $X_S^+$ and $X_S^-$. These branches
account for all finite equilibria, even when $d\ge N-1$.
\end{thm}

\begin{proof}
First work near $a_i$, $i<N$. Fix the sign of $r_N$ and choose one
of the $2^{N-2}$ sign patterns for the distances $r_j$ with $j<N$,
$j\ne i$. Let $H(x,\varepsilon)$ denote the field of all bodies
except $i$, using $x-a_j$ in the numerator. This field is analytic
near $(a_i,0)$, and
$H_0=H(a_i,0)$ satisfies $Q(H_0)\ne0$. Write $\delta=\sqrt\varepsilon$
and $r_i=\delta u$. For $u\ne0$ the equations are equivalent to
\[
 x-a_i=-\frac{\delta u^3}{c_i}H(x,\delta^2),\qquad
 u^4 Q(H(x,\delta^2))=c_i^2.
\]
At $\delta=0$ we obtain $x=a_i$ and $4$ distinct values of $u$.
The Jacobian is block triangular with invertible diagonal blocks.
The implicit function theorem gives the claimed branches. By the
second equation, every zero approaching $a_i$ must lie on one of them.

Next put $X=X_S^\pm$. The vectors $X-a_i$, $i\in S$, span the
complexification $V$ of the direction space of the $k$-plane through
$S$ and $a_N$. Their differences span a space of dimension $k-1$,
and $X-C_S$ supplies the remaining direction. Once we fix the sign
of $r_N$, there are $2^{N-1-k}$ choices for the signs of the
satellite distances outside $S$. There are unique coefficients $\gamma_i$ satisfying
\[
 \frac{X-a_N}{r_N(X)^3}+\sum_{i\in S}\gamma_i(X-a_i)=0.
\]
The sum $r_N(X)^{-3}+\sum_{i\in S}\gamma_i$ cannot vanish by affine
independence. Moreover, every $\gamma_i$ is nonzero. Otherwise $X$ would
lie in the affine span over $\mathbb C$ of $a_N$ and a proper subset
$T$ of $S$, with $Q_j(X)=0$ for $j\in T$. For $|T|\ge2$ this gives
$X=X_T^\pm$, where $Q_j(X)\ne0$ for every $j\in S-T$. For a singleton
the only possibility on the line is the satellite itself, and for
the empty set it is $a_N$. Both contradict $X\notin\mathbb R^d$.

Set $\delta=\varepsilon^{1/3}$ and $r_i=\delta u_i$ for $i\in S$.
The new equations are
\[
 \begin{split}
 Q_i(x)&=\delta^2 u_i^2\qquad(i\in S),\\
 0&=\frac{x-a_N}{r_N(x)^3}
    +\sum_{i\in S}\frac{c_i(x-a_i)}{u_i^3}
    +\delta^3\sum_{j<N,\ j\notin S}\frac{c_j(x-a_j)}{r_j(x)^3}.
 \end{split}
\]
At $\delta=0$ take $x=X$ and $u_i^3=c_i/\gamma_i$. To check
simplicity, let $(v,(\eta_i))$ lie in the kernel of the Jacobian.
The first equations imply $v\in V^\perp$. Projecting the linearized
field onto $V^\perp$ gives
\[
 \left(r_N(X)^{-3}+\sum_{i\in S}\gamma_i\right)v=0.
\]
Here $V$ is nondegenerate since it comes from a real subspace. Thus
$v=0$, and independence of the $X-a_i$ gives $\eta_i=0$ for all $i$.
The $3^k$ choices therefore persist as simple branches. These
branches account for every zero approaching $X$, since linear
independence forces the coefficients $\varepsilon c_i/r_i^3$ to
converge to the corresponding $\gamma_i$.

We now show that no other limits are possible. Take any sequence of
zeros with $\varepsilon\to0$. Divide the coefficients $m_i/r_i^3$
by the largest of their moduli and pass to a subsequence along which
the normalized coefficients converge to limits $\lambda_i$. Write
$I=\{i:\lambda_i\ne0\}$.

Suppose first that $\|x\|\to\infty$ in the Hermitian norm. Passing
to a further subsequence, assume that $x/\|x\|\to v$. The field
equation implies
\[
 \sum_i\lambda_i=0,\qquad \sum_i\lambda_i a_i=L v
\]
for some $L\in\mathbb C$. Indeed, the product of $\|x\|$ and the
sum of the normalized coefficients is bounded, so we may assume it
converges to $L$. Since the $\lambda_i$ sum to zero and at least one
is nonzero, $I$ contains a satellite. For each satellite $i\in I$
we have
$Q_i(x)/Q_N(x)=O(\varepsilon^{2/3})$ in modulus. As
$Q_i(x)-Q_N(x)=O(\|x\|)$, this gives $Q_N(x)=O(\|x\|)$ and
$Q_i(x)=o(\|x\|)$ for every satellite in $I$. Hence $Q(v)=0$
and $v$ is perpendicular to all differences of these satellites.
If $N\in I$, taking the scalar product with $v$ in the displayed
relation shows that the same holds for differences with $a_N$.
Thus $Lv$ belongs both to the direction space of the sites in $I$
and to its orthogonal complement. This direction space is the
complexification of a real subspace, so $Lv=0$. Its orthogonal
complement contains $v\ne0$, so the direction space is proper.
Our hypotheses imply $|I|\le d$ and hence affine independence,
contradicting $\sum_i\lambda_i=0$ and $\sum_i\lambda_i a_i=0$.

For a finite limit $X$ put $J=\{i:Q_i(X)=0\}$. This set cannot be
empty, since the field of the heavy body alone would then vanish at
$X$. It has
size at most $d$, as $d+1$ independent sites determine a real
circumcenter with positive radius. If $|J|\ge2$ then $X$ lies outside
the complex affine span of $J$, by the same circumcenter calculation.
In that case the vectors $X-a_i$ for $i\in J$ are independent.
If $N\in J$, then $I\subset J$, so the limiting equation
$\sum_i\lambda_i(X-a_i)=0$ rules out $|J|\ge2$. The remaining case $J=\{N\}$ is also impossible since the
heavy term has norm at least $|r_N|^{-2}$ and the other terms tend to
zero. We conclude that $N\notin J$ and $I\subset J\cup\{N\}$.

If $N\notin I$, the limiting field equation forces $J=\{i\}$ and
$X=a_i$ for some satellite $i$. Otherwise set $S=I-\{N\}$.
The coefficients in the limiting relation cannot sum to zero by
affine independence of $I$. Thus $X$ belongs to its complex affine
span. If $S$ were empty, we would have $X=a_N$, contradicting
$N\notin J$. If $S=\{i\}$, then $X=a_i$ and the heavy term would
remain uncancelled. Thus $|S|\ge2$, so $X=X_S^\pm$ and $J=S$.
\end{proof}

Summing the contributions recovers
\[
 D_{N,d}=2^{N-1}\left(2(N-1)+
 2\sum_{k=2}^{\min(d,N-1)}\binom{N-1}{k}(3/2)^k\right).
\]
In particular, at fixed $d\ge2$ the subsets of size $d$ alone
account for a fraction $1-O_d(1/N)$ of the zeros. For these subsets
the $2$ normals are determined by the satellites, independently of
the heavy body.

\begin{thm}
Fix $d\ge2$. For each $N$ assume that every set of at most $d+1$
sites is affinely independent. For each set $S$ of $2$ to $d$
satellites, assume that no other satellite lies on the sphere with
center $C_S$ and radius $R_S$. Suppose that the empirical distributions
of the satellites converge weakly to a probability measure $\mu$ on
$\mathbb R^d$. Assume that $d$ independent samples from $\mu$ are
affinely independent almost surely.
Let $\nu_{N,\varepsilon}$ be the projection to $\mathbb C^d$ of the
uniform probability measure on the zeros, counting each distance
class separately. Then
\[
 \lim_{N\to\infty}\lim_{\varepsilon\downarrow0}\nu_{N,\varepsilon}
     ={\rm law}(C+iR\,n)
\]
weakly, where $C,R$ are the circumcenter and circumradius of the $d$
samples in their affine hyperplane, and $n$ is chosen uniformly among
its $2$ unit normals. There exist thresholds $\eta_N\downarrow0$
such that $\nu_{N,\varepsilon_N}$ has the same weak limit whenever
$0<\varepsilon_N<\eta_N$.
\end{thm}

\begin{proof}
At fixed $N$ the preceding theorem gives the inner limit explicitly.
To sample from the contribution of the subsets of size $d$, choose
an ordered list of $d$ distinct satellite indices uniformly and then
choose either normal with probability $1/2$.
All subsets have equal weight, and the ordering changes neither the
center nor the pair of normal directions. Sampling with replacement
changes this distribution by at most the probability of repeated
indices, which is $O_d(1/N)$. On affinely independent lists the center,
radius and unordered normal pair vary continuously. The stated weak
limit follows by the continuous mapping theorem. For the last
assertion choose $\eta_N>0$ so small that every branch lies within $1/N$
of its limiting point whenever $0<\varepsilon_N<\eta_N$, decreasing
the thresholds if necessary to ensure $\eta_N\downarrow0$.
\end{proof}

For $d=2$, $C$ is the midpoint of the segment joining the samples
and $R$ is half its length. In coordinates $z=x_1+ix_2$,
$w=x_1-ix_2$, the choice of normal determines which sample gives $z$
and which gives $\bar w$. Since the samples are independent and
identically distributed, we recover the product law
$\mu\otimes\bar\mu$. In dimension $3$, the corresponding sphere is
the circumcircle of a random triangle.

\section{The law of a random circumsphere}

We now drop the assumption that one mass dominates all the others.
Fix $d\ge2$ and let $\Omega$ be a bounded open set in $\mathbb R^d$.
Let $\mu$ be a probability measure on $\Omega$ with a bounded density.
Assume that on each compact subset of $\Omega$ the density has a
positive lower bound. We understand both bounds in the almost everywhere sense.
Take an infinite sequence of independent points
with law $\mu$ and use the first $N$ as sites. We allow all $N$
masses to change with $N$.

\begin{thm}\label{bulk}
Suppose that the masses are positive and deterministic, with
$\max_i m_i/\min_i m_i\le N^A$ for some fixed $A$. Count each
complex zero with its multiplicity and project it to its position.
As $N\to\infty$ the resulting empirical probability measures converge
weakly, almost surely, to
\[
 \Lambda_\mu={\rm law}(C+iR\,n),
\]
where $C$ and $R$ are the center and radius of the circumsphere of
$d$ independent samples from $\mu$ in their affine hyperplane.
Given the samples, choose $n$ uniformly from the $2$ unit normals
to this hyperplane. The conclusion holds both for all compact zeros
projected to $\mathcal Q$ and for the finite zeros alone, normalized
by their own count on $\mathbb C^d$.
\end{thm}

For each fixed choice of masses the exceptional site configurations
have probability zero. Thus, almost surely, the generic conclusions
of Section 3 hold simultaneously for every $N$ in the given array.
We first prove convergence on the compact quadric. The result for
finite zeros will follow because the limiting law gives full mass
to the affine chart.

We vary just one mass. Divide all masses by the last one and then
replace the last entry by a parameter $t$. This gives the family
\[
 (c_1,\ldots,c_{N-1},t),\qquad N^{-A}\le c_i\le N^A .
\]
The original system corresponds to $t=1$. For large $t$ we can use
the calculation in Section 7. To compare the $2$ regimes we need to
control the zeros near the loci where a squared distance vanishes.

Write $Z=[X_0:X:T]\in\mathcal Q$. Let $\omega$ be the restriction
to $\mathcal Q$ of the Fubini-Study form normalized to have integral
one on a projective line. Set
\[
 L_a(Z)=T-2a\cdot X+|a|^2 X_0,\qquad
 \lambda_a(Z)=\log\frac{|L_a(Z)|}{\|(X_0,X,T)\|}.
\]
The norm here and in the estimates below is Hermitian. Write
\[
 V_N=\frac1N\sum_{j=1}^N\lambda_{a_j},\qquad
 V=\int\lambda_a\,d\mu(a),\qquad
 T_N=\omega+dd^c V_N,\qquad T_*=\omega+dd^c V ,
\]
where $dd^c=(i/\pi)\partial\bar\partial$. Here $T_*$ is a current and $T$ is a scalar coordinate. By the
Poincar\'e-Lelong formula, $T_N$ and $T_*$ are averages of the
currents of integration over $L_a=0$, taken with respect to the
empirical site distribution and $\mu$, respectively. We use the same potentials
to define the pullbacks to any curve that lies in none of the
sampled hyperplanes.

\begin{lem}\label{potential}
The function $V$ is continuous on $\mathcal Q$ and almost surely
\[
 \limsup_N\sup_{\mathcal Q}(V_N-V)\le0 .
\]
There is an open set $U$ in the affine chart with $\Lambda_\mu(U)=1$
on which $T_*$ locally dominates a positive multiple of $\omega$.
This inequality persists under pullback to any holomorphic curve.
\end{lem}

\begin{proof}
Choose a unit representative of $Z$. The polynomial $a\mapsto L_a(Z)$
has degree at most $2$, and the norm of its coefficient vector has
a uniform positive lower bound. On a fixed bounded box the Lebesgue
measure of $\{a:|L_a(Z)|<u\}$ is therefore $O(u^\alpha)$ for some
$\alpha>0$, uniformly in $Z$ and $0<u<1$.

We recall the elementary polynomial estimate used here and below.
On a fixed interval, if a polynomial has degree at most $k$
with $k\ge1$ and some coefficient has modulus at least $b>0$, the set where its
modulus is less than $u$ has length $O_k((u/b)^{1/k})$. This follows
by interpolation at $k+1$ points of the set separated by a fixed
fraction of its length. In several variables, expand in one variable
and choose a coefficient polynomial in the others whose coefficient
norm has a uniform positive lower bound. Use induction to bound the
measure of the set where this polynomial has modulus less than
$\sqrt u$, then apply the interval estimate on each remaining fiber.
The argument also works for complex coefficients.

Thus the logarithms are uniformly integrable in $a$. Truncating them
from below at $-M$ gives continuous kernels on a compact product.
The corresponding potentials converge uniformly to $V$ as $M\to\infty$,
so $V$ is continuous. For each integer $M$, weak convergence of the
empirical site measures and compactness of the family of truncated
kernels give uniform convergence of the truncated empirical potentials.
Removing the truncation on the empirical side can only decrease the
values. Letting $M\to\infty$ gives the asserted upper bound.

For the positivity assertion, take $x=C+iRn$ arising from affinely
independent points $p_1,\ldots,p_d\in\Omega$. Then $Q_{p_j}(x)=0$
for all $j$, where $Q_p(x)=(x-p)\cdot(x-p)$. At each $p_j$ the real
differential of $a\mapsto Q_a(x)$ has rank $2$, since $C-p_j$ and
$Rn$ are nonzero orthogonal real vectors. Choose smooth densities
supported in small disjoint neighborhoods of the $p_j$, positive at
the respective points and with sum bounded above by the density of
$\mu$. For each such density $\psi$ the average of the corresponding
divisors is a smooth positive form near $x$. Up to a common positive
constant, its value on a tangent vector $v$ is
\[
 \int_{\{a:Q_a(x)=0\}}
 \frac{|(x-a)\cdot v|^2\,\psi(a)}
 {J_2(a\mapsto Q_a(x))}\,d\mathcal H^{d-2}(a),
\]
where $J_2$ is the real $2$-dimensional Jacobian. This follows by
using the real and imaginary parts of $Q_a$ as $2$ of the integration
coordinates in $a$, or by regularizing $\log|Q_a|$ and applying the
coarea formula. When $d=2$ the integral uses counting measure.
The sum of these forms is positive definite since the $d$ vectors
$x-p_j$ span $\mathbb C^d$. Their differences span the directions
parallel to the hyperplane, and their common imaginary part gives
the normal. By continuity the lower bound holds in a neighborhood
of $x$. The union of these neighborhoods gives the required set $U$.
The inequality persists under pullback because the continuous local
plurisubharmonic potentials of the difference restrict to subharmonic
functions on the curve.
\end{proof}

\subsection*{Uniform estimates for all distance signs}

We need a single threshold in Theorem \ref{dominant} that works
for every branch and every choice of signs. Fix sites in $\Omega$
satisfying the hypotheses of Section 7. Let $X$ be any limiting point
associated with a selected set $S$, including $X=a_i$ for $S=\{i\}$.
For $|S|\ge2$ put
\[
 W=(X-a_i)_{i\in S},\qquad H=W^tW,\qquad
 \alpha=-H^{-1}W^t(X-a_N),
\]
where $W$ has columns $X-a_i$. These columns form a basis of the
complexified direction space of the affine span of the selected
sites and $a_N$, so $H$ is invertible. In fact, subtracting squared
distances gives $H_{ij}=-|a_i-a_j|^2/2$. In the notation of Section 7
we have $\gamma_i=r_N(X)^{-3}\alpha_i$. In particular, each $\alpha_i$
and the sum $1+\sum_{i\in S}\alpha_i$ are nonzero.

Let $\sigma$ be the minimum of $1/N$ and the quantities
\[
 \frac{1}{1+\|X\|^2},\qquad |Q_j(X)|\quad(j\notin S),\qquad
 R_S,\quad |\det H|,\quad |\alpha_i|,\quad
 \left|1+\sum_{i\in S}\alpha_i\right| ,
\]
taken over all choices of $S,X$ and the indicated indices. We use
the last $4$ entries only when $|S|\ge2$, with $i\in S$. Thus
$\sigma>0$ depends only on the sites. Put
$K=\max_{i<N}\{1,c_i,c_i^{-1}\}$.

\begin{lem}\label{quantitative}
For a sufficiently large exponent $b$, depending only on $d$ and
an upper bound for the norms of the sites, put $L=(K/\sigma)^b$.
For $0<\varepsilon\le L^{-24}$ the branches in
Theorem \ref{dominant} account for all $D_{N,d}$ equilibria, each
finite and simple. On every branch we have
\[
 \|x-X\|\le 2L^2\delta,\qquad
 (2L)^{-1}\delta\le |r_i|\le 2L\delta\quad(i\in S),\qquad
 |r_j|\ge L^{-1}\quad(j\notin S),
\]
where $\delta=\sqrt{\varepsilon}$ for a singleton and
$\delta=\varepsilon^{1/3}$ otherwise.
\end{lem}

\begin{proof}
Throughout the proof we bound quantities by fixed powers of
$K/\sigma$. The exponents may depend only on $d$ and the bound on
the norms of the sites. Write the rescaled equations of Section 7
as $G(y,\delta)=0$, with $y=(x,(u_i)_{i\in S})$. Let $y_0=(X,u^0)$
be a limiting root and put $J=D_yG(y_0,0)$. We first bound $y_0$,
the reciprocals of the $u_i^0$ and $J^{-1}$.

For a singleton use $(u_i^0)^4=c_i^2 Q_N(X)^2$ and the triangular
Jacobian with diagonal blocks $I$ and $4(u_i^0)^3/Q_N(X)^2$.
For several sites, the cofactor formula bounds $H^{-1}$ and hence
the $\alpha_i$. The equations $(u_i^0)^3=c_i/\gamma_i$ then bound
the roots and their reciprocals. To bound $J^{-1}$, solve the
linearized system for $(v,\eta)$. Its first block prescribes $2W^tv$
and thus determines the component $WH^{-1}W^tv$ of $v$ in the column
space of $W$. In the field equation the coefficient of $v$ is
\[
 r_N(X)^{-3}\left(1+\sum_{i\in S}\alpha_i\right)I
       -3r_N(X)^{-5}(X-a_N)(X-a_N)^t ,
\]
and the coefficient of $\eta$ is $W$ times the diagonal matrix
with entries $-3c_i/(u_i^0)^4$. Projecting onto the orthogonal
complement of the column space determines the remaining component
of $v$ by division by the scalar multiplying $I$. Its reciprocal is
bounded by a fixed power of $K/\sigma$. Applying $H^{-1}W^t$ now
determines $\eta$ with a bound of the same form.

On a ball about $(y_0,0)$ of radius $(K/\sigma)^{-c}$ for a sufficiently
large fixed $c$, the quadratic expression for $Q_j$ gives
$|Q_j(x)-Q_j(X)|\le |Q_j(X)|/2$ for $j\notin S$, and we also have
$|u_i|\ge |u_i^0|/2$ for $i\in S$. For each prescribed sign the
unselected square roots admit holomorphic branches on this ball.
The first and second derivatives of $G$ are bounded there by fixed
powers of $K/\sigma$. Indeed, differentiation introduces only fixed
powers of these denominators, and each sum has at most $N\le1/\sigma$
terms. The same estimate holds for the first real derivatives in $x$
of $\lambda_{a_j}([1:x:Q(x)])$ for $j\notin S$. For example, the first derivative of $Q_j(x)^{-3/2}$ in a unit
direction is bounded by $3\|x-a_j\||Q_j(x)|^{-5/2}$, and the next
derivative by
\[
 3|Q_j(x)|^{-5/2}+15\|x-a_j\|^2|Q_j(x)|^{-7/2}.
\]
Since we sum absolute values, the estimates hold for every choice
of signs at the unselected sites.

Choose $b\ge1$ large enough that $L\ge4$, the preceding ball contains
the ball of radius $L^{-1}$, and all the upper bounds just obtained,
including those for $1/|r_j|$ with $j\notin S$, are at most $L$. For
$|\delta|\le L^{-8}$ the map $y\mapsto y-J^{-1}G(y,\delta)$ on the
closed ball of radius $L^{-4}$ about $y_0$ has derivative norm at
most $L^2(L^{-4}+L^{-8})<1/2$. It moves the center by at most
$L^2|\delta|<L^{-4}/2$. The map is therefore a contraction of the ball into itself.
Its unique fixed point lies within $2L^2|\delta|$ of $y_0$, and the
Jacobian of $G$ there is invertible. Since $L^{-1}\le |u_i^0|\le L$,
these bounds give the stated estimates.
For $\delta\ne0$ the rescaling is invertible, and the elimination
in the singleton case divides only by units. Simplicity therefore
holds in the original coordinates.

The small distances identify $S$, since $2L\delta<L^{-1}$. For a
fixed $S$ of size at least $2$, the distance between the $2$ limiting
points is $2R_S\ge2\sigma$. At a fixed limiting point distinct
rescaled roots are at least $L^{-1}$ apart, since some coordinate
differs by the choice of a cube root or a fourth root. Once we fix
the sign of the distance to the heavy body, the signs at the other
unselected sites distinguish the remaining sheets. The resulting
branches are therefore distinct. Since $\varepsilon\sum_{i<N}c_i<1$,
no sign list is balanced, so the sites are admissible. By Theorem 3.1
the compact count equals the sum of the branch counts in Section 7.
This proves that we have found all the zeros.
\end{proof}

\subsection*{Separation and the comparison measures}

Only the geometry of the sites enters the next estimate. The number
of quantities to be checked grows at most polynomially in $N$.

\begin{lem}\label{separation}
There is a deterministic $B$, depending only on $d$ and $\mu$, such
that almost surely $\sigma\ge N^{-B}$ for all sufficiently large $N$.
\end{lem}

\begin{proof}
The sites satisfy the hypotheses of Section 7 almost surely for each
$N$. Indeed, failure of affine independence forces a Gram determinant
to vanish, and the condition that an extra site lies on one of the
spheres also gives a polynomial equation after clearing denominators.
None of these polynomials vanishes identically.

Apart from $1/N$, the quantities defining $\sigma$ have squares
that are rational functions of at most $d+2$ sites. This is immediate
for singletons. For $|S|\ge2$, the real Gram systems express $C_S$,
$R_S^2$ and the perpendicular displacement $h$ of $a_N$ from the
affine span of $S$ as rational functions of the sites. Since
$X=C_S\pm iR_S h/|h|$, the only radical in $X$ is
$\sqrt{R_S^2/|h|^2}$. Multiplying a rational expression in $X$ with
real coefficients by its conjugate eliminates this radical. This
applies in particular to the $\alpha_i$. We also have
$\|X\|^2=|C_S|^2+R_S^2$.

For fixed $d$ only finitely many rational functions occur up to
relabeling. Write each as a quotient of polynomials. The denominators
are bounded above on a fixed box containing the sites, and the
geometric conditions above ensure that no numerator vanishes
identically. Apply the sublevel estimate of Lemma \ref{potential}
to each numerator, using the bounded product density, and sum over
the index choices. For $B>1$ this gives
$P(\sigma<N^{-B})\le C N^{d+2-2B\eta}$ for some $\eta>0$. Choose $B$
so that the exponent is less than $-1$ and apply the Borel-Cantelli
lemma.
\end{proof}

Let $\nu_t$ be the empirical probability measure on the compact
zeros projected to $\mathcal Q$ when the last mass is $t$.
Put $M_N=\exp(\sqrt N)$ and let $\beta_N$ be the uniform probability
measure on $[M_N,2M_N]$. We compare $\nu_1$ with the average
$\bar\nu_N=\int\nu_t\,d\beta_N(t)$.

\begin{lem}\label{large}
Almost surely the comparison measures satisfy
\[
 \bar\nu_N\longrightarrow\Lambda_\mu,\qquad
 \int (V-V_N)\,d\bar\nu_N\longrightarrow0
\]
as $N$ tends to infinity.
\end{lem}

\begin{proof}
Put $s_N=\log M_N$. We use only $\log L=o(s_N)$ and $s_N=o(N)$,
which hold almost surely by Lemma \ref{separation} and the mass
bound. Divide the masses by $t$ and take $\varepsilon=1/t$.
For large enough $N$, Lemma \ref{quantitative} applies throughout
the interval.
The displacement from each limiting point is at most
$2L^2e^{-s_N/3}=o(1)$. The sampling argument in Section 7 gives
weak convergence uniformly in $t$, since the subsets of size $d$
carry all but $O_d(1/N)$ of the mass.

At each zero write $Z(x)=[1:x:Q(x)]$. The logarithm of the norm of
this representative is $O(\log L)$. For $i\in S$, $\lambda_{a_i}(Z(x))$ is
$O(s_N+\log L)$ in absolute value by the bounds on $|r_i|$. Since
$|S|\le d$, these terms contribute $o(1)$ to $V_N$. For $j\notin S$,
$\lambda_{a_j}(Z(x))$ differs from $\lambda_{a_j}(Z(X))$ by at most
$2L^3 e^{-s_N/3}=o(1)$ by the derivative estimate. The value at $X$ is $O(\log L)$, so we may discard the heavy index and the
branches with $|S|<d$ at a cost $O_d((\log L)/N)$.

It remains to average $\lambda_{a_j}(Z(X_S^\pm))$ over $|S|=d$
and $j<N$ outside $S$. Averaging over the $2$ normals removes the
dependence on the heavy site. More precisely, put
\[
 f(p_1,\ldots,p_d,a)=\frac12\sum_{\pm}\lambda_a(Z(C\pm iRn)),
\]
where $C,R$ are the circumcenter and radius of $p_1,\ldots,p_d$ and
$n$ is either unit normal to their affine hyperplane.
Write $T$ for a set of $d+1$ satellite indices and $f_T$ for the
average of $f$ over the $d+1$ choices of the last index in $T$.
The remaining contribution to $\int V_N\,d\bar\nu_N$ is, up to $o(1)$,
\[
 \frac{2^{N-d}3^d\binom{N-1}{d}}{D_{N,d}}\,
 \frac{N-1-d}{N}\,
 \binom{N-1}{d+1}^{-1}\sum_{|T|=d+1}f_T .
\]
The first factor is the fraction of branches coming from $d$ sites.
The first $2$ factors tend to $1$, and the last average is a
$U$-statistic of order $d+1$. Its kernel is integrable by the uniform
sublevel bound conditional on the first $d$ sites. By Hoeffding's
strong law \cite{Hoeffding} the average converges almost surely to
$\int V\,d\Lambda_\mu$. Weak convergence and continuity of $V$
give $\int V\,d\bar\nu_N\to\int V\,d\Lambda_\mu$ as well.
\end{proof}

\section{Changing one mass}

To finish the proof of Theorem \ref{bulk}, we compare the zeros at
$t=1$ with those for $M_N\le t\le 2M_N$. Individual zeros may travel
a long way. We control the change in their distribution using $2$
properties of the family. Its degree in the position variable is
small compared with $D_{N,d}$, and a squared distance can vanish
only over $t=0$ or $t=\infty$.

Fix a realization as in Lemma \ref{large} and take $N$ sufficiently
large. Put $D=D_{N,d}$ and let $t$ vary on the complex projective
line. Consider the open set of parameters for which the $D$ equilibria
are simple and finite and no sign list is balanced. The calculation
for large $t$ shows that this set is nonempty. By algebraicity its
complement is finite.

Over this open set consider the incidence variety of the $D$ equilibria
with their distance data. Take its closure in the product of the
resolved space with the parameter line. Let $\mathcal C$ be the
disjoint union of the normalizations of its irreducible components.
The projections to the parameter and position coordinates give maps
\[
 b:\mathcal C\longrightarrow P^1,\qquad
 f:\mathcal C\longrightarrow\mathcal Q .
\]
The map $b$ is finite of degree $D$, while $f$ forgets the distance
data and blows down the exceptional divisor. We have
\[
 \nu_t=D^{-1}f_* b^*\delta_t
\]
on the open set and also at $t=1$. Indeed, the proof of flatness
for analytic motions in Section 4 applies equally well when we vary
one mass near $t=1$. Since the sites are generic for the original
mass list, all points of this fiber are simple on the resolved space,
including those associated with balanced sign lists.

\begin{lem}\label{area}
Each divisor $f^*(L_i=0)$ is supported over $0,\infty$. The area
$A_N=\int_{\mathcal C}f^*\omega$ satisfies
\[
 A_N\le 2d\sum_{j=0}^{\min(d-1,N-1)}
     2^{N-1-j}3^j\binom{N-1}{j}\binom{d-1}{j}.
\]
In particular $A_N/D=O_d(1/N)$.
\end{lem}

\begin{proof}
Suppose $L_i$ vanishes for a finite nonzero complex value of $t$.
Then the common value of the $y_j^2L_j$ is zero. The classification
of points with this property in Section 2 uses only affine independence
and the fact that the masses are nonzero. Thus the point must lie over
a site. But at each site the persistent solution already accounts for
the full local length $2^{N-1}$ in this fiber. Indeed, isolate the site
in a small ball with no zeros on its boundary. Conservation of the local
intersection number and the calculation at the site exclude every
other zero in the ball for nearby parameters. This holds even if some
other part of the special fiber has positive dimension. Such a point
therefore cannot belong to the closure of our family.

To compute the area, intersect $\mathcal Q$ with a general hyperplane.
Every point of $\mathcal C$ projecting to infinity lies over an
excluded parameter, since the fibers over the open set are affine.
There are only finitely many such points, as $b$ is finite and only
finitely many parameters were excluded. We can therefore choose the
hyperplane to avoid the images of all excluded fibers and of all
components on which $f$ is constant. Its pullback then consists of
$A_N$ distinct simple points in total. Indeed, on each nonconstant
component a general hyperplane avoids the finitely many critical
values of $f$ and meets the image transversely. This counts preimages
separately even when several project to the same point.

We count these points on the smooth product before the blowup,
$Y_0=\mathcal Q\times P^{N-1}\times P^1$, keeping the distance and
parameter coordinates. Over the open set the blowup is an isomorphism
along the incidence variety. Simplicity of the fibers makes this
variety smooth there, so normalization is also an isomorphism. Write $t=t_1/t_0$.
In $s,B$ use the homogeneous coefficients
$(t_0 c_1,\ldots,t_0 c_{N-1},t_1)$, and denote the parameter
hyperplane class by $P$. The $N-1$ distance equations have class
$H+2Y$, the $d$ scalar equations $sX-X_0B=0$ have class $H+3Y+P$,
and the hyperplane has class $H$. These equations cut out each of
the $A_N$ points transversely, since $X_0\ne0$ there.

Elsewhere the equations may have excess components. For an upper bound,
choose disjoint neighborhoods of the transverse points. Each point
persists under small perturbations by the implicit function theorem.
All the line bundles just listed are globally generated. Thus the
common zero set of general sections is either empty or transverse
of the expected dimension $0$. Indeed, the universal evaluation map
is surjective in the section variables, so generic smoothness applies
to the projection of the incidence variety onto the space of sections.
We can choose such sections arbitrarily close to the given ones.
The top Chern class formula of Fulton \cite{Fulton} now gives
\[
 \begin{split}
 A_N&\le\int_{Y_0} H(H+2Y)^{N-1}(H+3Y+P)^d\\
 &=d\int_{\mathcal Q\times P^{N-1}}
                 H(H+2Y)^{N-1}(H+3Y)^{d-1}.
 \end{split}
\]
Taking $H^j$ from $(H+2Y)^{N-1}$ and $H^{d-1-j}$ from $(H+3Y)^{d-1}$,
then using $\int_{\mathcal Q}H^d=2$, gives the stated sum.
Its polynomial factor has degree $d-1$ in $N$, one less than for $D$.
\end{proof}

Let $[z,t]$ denote the chordal distance on the parameter sphere,
normalized to be at most one. For a sufficiently large absolute
constant $C_0$ define a function on $\mathcal C$ by
\[
 g=C_0\sqrt N-\log[b,1]+\int\log[b,t]\,d\beta_N(t).
\]
The function $g$ satisfies
\[
 g\ge0,\qquad g|_{b^{-1}(\{0,\infty\})}=O(\sqrt N),\qquad
 dd^c g=b^*(\beta_N-\delta_1).
\]
Indeed $\int-\log[z,t]\,d\beta_N(t)\le\log M_N+O(1)$ uniformly in
$z$. For $|z|>4M_N$ use $|z-t|\ge |z|/2$, and otherwise scale by
$M_N$ and use the uniform integrability of the logarithmic singularity
on $[1,2]$. At infinity use the limiting chordal distance. For the last
identity, the terms from the spherical area form cancel because
the $2$ measures have the same total mass.

\begin{proof}[Proof of Theorem \ref{bulk}]
By the divisor assertion of Lemma \ref{area}, the positive measure
$f^*T_N$ has mass $A_N$ and is carried by the fibers where
$g=O(\sqrt N)$. Consequently
\[
 0\le \frac1D\int_{\mathcal C}g\,f^*T_N
       \le O(\sqrt N)\frac{A_N}D=o(1).
\]
On the compact curves, integration by parts gives
\[
 \frac1D\int_{\mathcal C} g\,f^*(T_*-T_N)
   =\int_{\mathcal Q}(V-V_N)\,d(\bar\nu_N-\nu_1).
\]
To justify this step, write $f^*(T_*-T_N)=dd^c((V-V_N)\circ f)$.
The potential $(V-V_N)\circ f$ is continuous except for logarithmic
singularities over $0$ and $\infty$, where $g$ is smooth. Conversely,
$g$ has logarithmic poles only over $1$, where $(V-V_N)\circ f$ is
continuous. The identity follows by symmetry of the Green kernel on
each component. The local Riesz formula ensures that a logarithmic
pole is integrable against the Laplacian of a continuous subharmonic
function. The averaged logarithm in $g$ is continuous, so the same
argument applies to it.

By Lemma \ref{large} the integral against $\bar\nu_N$ tends to zero.
By Lemma \ref{potential} the integral against any probability measure
avoiding the poles is bounded below by $-o(1)$, uniformly in the
measure. This applies in particular to $\nu_1$.
Combining these estimates with the bound for $f^*T_N$ and using
positivity gives
\[
 0\le \frac1D\int_{\mathcal C}g\, f^*T_*=o(1).
\]
Take any smooth real function $\varphi$ compactly supported in $U$.
The $2$ forms $\pm dd^c\varphi$ are bounded above by a constant times
$T_*$ on this set, including after pullback. Hence
\[
 \left|\int\varphi\,d(\bar\nu_N-\nu_1)\right|
 =\left|\frac1D\int_{\mathcal C}g\,dd^c(\varphi\circ f)\right|
 \le\frac{C_\varphi}D\int_{\mathcal C}g\,f^*T_*=o(1).
\]
Every subsequential limit of $\nu_1$ on the compact quadric thus agrees
with $\Lambda_\mu$ on $U$. Since $\Lambda_\mu(U)=1$, it agrees
everywhere. Relatively compact open sets in the affine chart can have
$\Lambda_\mu$ measure arbitrarily close to $1$, so the mass at
infinity tends to zero and the finite parts are tight. Deleting the
points at infinity and renormalizing therefore gives the same limit
on $\mathbb C^d$.
\end{proof}

The same argument allows the ratio of the largest to the smallest
mass to grow subexponentially.

\begin{cor}
The conclusion of Theorem \ref{bulk} holds for deterministic positive
masses satisfying $\log(\max_i m_i/\min_i m_i)=o(N)$.
\end{cor}

\begin{proof}
Put $B_N=\log(N\max_i m_i/\min_i m_i)$ and $b_N=\sqrt{NB_N}$.
Replace $M_N=\exp(\sqrt N)$ by $M_N=\exp(b_N)$. In the notation of
Lemma \ref{quantitative} we now have
\[
 \log L=b(\log K+\log(1/\sigma))=O(B_N)=o(b_N)
\]
almost surely by Lemma \ref{separation}. Also $b_N=o(N)$.
These are exactly the estimates on $\log L$ and $\log M_N$ used
in Lemma \ref{large}. Replacing $\sqrt N$ by $b_N$ in $g$ costs
$O_d(b_N A_N/D)=o(1)$, so the same comparison applies.
\end{proof}

\section{The density and its tail}

We now compute the density of the limiting measure $\Lambda_\mu$ of
Section 8. Write $x=c+iRn$, where $c\in\mathbb R^d$, $R>0$ and $n$
is a real unit vector. Let $S_n$ be the unit sphere in $n^\perp$.
In an orthonormal basis of $n^\perp$ put $w(\theta)=(1,\theta)^t$
for $\theta\in S_n$. Extend the site density $\rho$ by zero outside
$\Omega$ and put
\[
 M(c,R,n)=\int_{S_n} w(\theta)w(\theta)^t
                  \rho(c+R\theta)\,dS(\theta),
\]
where $dS$ denotes surface area, or counting measure if $d=2$.
The determinant of $M$ is independent of the choice of basis.

\begin{samepage}
\begin{thm}\label{density}
The density of $\Lambda_\mu$ with respect to Lebesgue measure on
$\mathbb C^d$ is
\[
 \frac{d!}{2}R^{d(d-2)}\det M(c,R,n)
\]
almost everywhere. In the plane the radius is bounded. For every
$d\ge3$ there is a constant $0<K_\mu<\infty$ such that
\[
 P(R>t)\sim K_\mu t^{-2}
\]
as $t\to\infty$. Thus $R$ has finite mean and infinite second moment
in every dimension $d\ge3$.
\end{thm}
\end{samepage}

\begin{proof}
Fix affinely independent points $p_1,\ldots,p_d$. The map
$x\mapsto(Q_{p_j}(x))_j$ has $2$ simple zeros, one for each choice
of normal. At either zero the real Jacobian of this map is
$4^d|\det(x-p_j)_j|^2$, where the vectors $x-p_j$ are the rows
of the matrix.

We choose each zero with probability $1/2$. To compute its density
at $x$, we integrate over the configurations of sites with
$Q_{p_j}(x)=0$ for every $j$. The integrand is the product of the
site densities times half the Jacobian above, divided by the product
of the $2$-dimensional Jacobians of $p_j\mapsto Q_{p_j}(x)$.
Indeed, we can locally solve each complex equation for $2$ real
coordinates of $p_j$, keeping the others as parameters. Implicit
differentiation in the $2d$ real coordinates of $x$ gives the quotient
of determinants. The coarea formula then converts the integrals in
the remaining coordinates into surface integrals. A partition of
unity combines these local calculations, and the degenerate
configurations have probability zero.

For fixed $x$, the equation $Q_{p_j}(x)=0$ says precisely that
$p_j=c+R\theta_j$ for some $\theta_j\in S_n$. The gradients of the
real and imaginary parts with respect to $p_j$ are orthogonal and
both have length $2R$. Thus the Jacobian for each site is $4R^2$
and the surface element is $R^{d-2}dS(\theta_j)$. In the basis
consisting of $n$ and the chosen basis of $n^\perp$, we have
$|\det(x-p_j)_j|^2=R^{2d}\det(w(\theta_j)^t)_j^2$.
Combining these factors gives
\[
 \frac12 R^{d(d-2)}
 \int_{S_n^d}\det(w(\theta_j)^t)_j^2
       \prod_{j=1}^d\rho(c+R\theta_j)\,dS(\theta_j).
\]
Expanding the square of the determinant and integrating one row at a
time gives $d!\det M$ for the integral. This proves the density formula.

For $d=2$, the set $c+RS_n$ consists of the endpoints $p_1,p_2$ of
a segment, and the density reduces to $4\rho(p_1)\rho(p_2)$. The
coordinate map $(x_1,x_2)\mapsto(z,w)$ in Section 1 has real
Jacobian $4$, so we recover the product law of \cite{plane}. The
radius is half the length of the segment and is therefore bounded.

Suppose now that $d\ge3$ and put $k=d-2$. Enclose the support of
$\mu$ in a fixed ball about the origin. For large $R$, only a small
cap of the sphere $c+RS_n$ can meet this ball. To describe the cap,
write
\[
 c=h n-(R+s)e,\qquad
 \theta_j=\sqrt{1-|z_j|^2/R^2}\,e+z_j/R ,
\]
where $-e\in S_n$ is the direction of the projection of $c$ onto
$n^\perp$ and $z_j\in\{n,e\}^\perp$. Since $|c+R\theta_j|$ remains
bounded, so do $h,s$ and the $z_j$, uniformly in $R$.
The volume elements for $c$ and $Rn$ are $(R+s)^k\,dh\,ds\,dS(e)$
and $R^{d-1}dR\,dS(n)$, respectively. Each angular element is
$R^{-k}(1-|z_j|^2/R^2)^{-1/2}dz_j$.

Take $e$ as the last basis vector in $n^\perp$ and subtract the
first column of the determinant from the last. Uniformly for bounded
$z_j$, we obtain
\[
 R^d\det(w(\theta_j)^t)_j
 \longrightarrow -\frac12\Delta(z),\qquad
 \Delta(z)=\det(1,z_j^t,|z_j|^2)_j .
\]
Indeed, the $k$ tangent columns give $R^{-k}$ and the last column
gives $R^{-2}$. The powers in the radial density combine to
$R^{dk-kd-2d+k+d-1}=R^{-3}$. Its coefficient tends to
\[
 \frac18\int \Delta(z)^2
    \prod_{j=1}^d\rho(hn-se+z_j)\,
    dz_1\ldots dz_d\,dh\,ds\,dS(e)\,dS(n).
\]
Here $h,s$ range over $\mathbb R$ and each $z_j$ ranges over the
$k$-dimensional space $\{n,e\}^\perp$. For continuous densities of
compact support the limit follows by dominated convergence. To
handle measurable densities, observe that $c+R\theta_j$ differs from
$hn-se+z_j$ by a translation along $e$ of size $O(1/R)$ depending
only on $z_j$ and $R$. In the coordinates $(h,s,z_j)$ this is a
shear with Jacobian $1$. Approximate $\rho$ in $L^1$ by continuous
densities supported in a common ball and satisfying the same uniform
bound. Replacing one factor at a time costs at most a constant times
the $L^1$ error, uniformly in $R$, by the shear formula and the
bounded ranges of the other variables.

The coefficient is finite. To see that it is positive, translate
the origin to the center of a ball contained in $\Omega$ and take
$h,s,z_j$ small. The density has a positive lower bound there,
and $\Delta$ is not identically zero
on any such product of balls because the constant, the coordinate
functions and the squared norm are linearly independent on every
open ball in $\mathbb R^k$. Integrating the radial density from
$t$ to infinity gives the claim, with $K_\mu$ equal to half the
coefficient of $R^{-3}$.
\end{proof}

\subsection*{Uniform points in a ball}

Suppose that $\mu$ is uniform on the unit ball in $\mathbb R^d$,
with $d\ge3$. Write $\kappa_j=\pi^{j/2}/\Gamma(1+j/2)$ for the
volume of the unit ball in $\mathbb R^j$. We first compute the
density when the entire circumsphere lies inside the ball. We then
evaluate the tail constant for large spheres.

Put $h=c\cdot n$ and $\delta=|c-hn|$. The farthest point of
$c+RS_n$ from the origin has squared norm $h^2+(\delta+R)^2$.
Thus the circumsphere lies inside the open ball precisely when
$h^2+(\delta+R)^2<1$. This can happen even when $|c|+R>1$.
Throughout this region,
\[
 M=\frac{(d-1)\kappa_{d-1}}{\kappa_d}
         {\rm diag}\left(1,\frac1{d-1},\ldots,\frac1{d-1}\right).
\]
Indeed, the angular density is constant and each squared coordinate
on $S_n$ has mean $1/(d-1)$. The density in $\mathbb C^d$ becomes
\[
 \frac{d!(d-1)}2\left(\frac{\kappa_{d-1}}{\kappa_d}\right)^d
 R^{d(d-2)}.
\]
Integrating over $h$ and the angular variables gives a joint density
for $\delta$ and $R$ proportional to
\[
 \delta^{d-2} R^{d(d-1)-1}\sqrt{1-(\delta+R)^2},
 \qquad \delta,R>0,\quad\delta+R<1 .
\]
Conditioning on containment gives the joint law obtained by
Le Ca\"er \cite{LC} for $n=d-1$ in his notation.

For $d=3$ the density on this region of $\mathbb C^3$ is $81R^3/32$.
After angular integration the volume elements for $Rn$ and $c$ are
$4\pi R^2\,dR$ and $2\pi\delta\,d\delta\,dh$, respectively.
Thus the probability of containment is
\[
 \frac{81\pi^2}{2}\int_0^1\int_0^{1-R}
        \delta R^5\sqrt{1-(\delta+R)^2}\,d\delta\,dR
 =\frac{81\pi^2}{84}\int_0^1 v^7\sqrt{1-v^2}\,dv
 =\frac{12\pi^2}{245}.
\]

Bak\'o-Szab\'o, Besau and Fodor \cite[Theorem 5.2]{BBF}
studied the tail of the circumradius of $3$ independent uniform
points in a ball of arbitrary dimension. In dimension $3$ their
tail constant is $3/55$. Here we take exactly $d$ points in
dimension $d$.

\begin{cor}\label{ball}
Let $d\ge3$ and choose $d$ points independently and uniformly in the
unit ball of $\mathbb R^d$. The radius $R$ of their circumsphere in
their affine hyperplane satisfies
\[
 \lim_{t\to\infty}t^2 P(R>t)
  =K_d=\frac{d(d-1)(d-2)}{2(d+2)(d^2+2)} .
\]
In particular $K_3=3/55$, $K_4=1/9$ and $K_d\to1/2$ as $d\to\infty$.
\end{cor}

\begin{proof}
Set $k=d-2$ as in the proof of Theorem \ref{density}. In the integral
for $K_\mu$ each $z_j$ ranges over the $k$-ball of radius
$\sqrt{1-h^2-s^2}$ when $h^2+s^2<1$. Write $a=\sqrt{1-h^2-s^2}$ and substitute
$z_j=a u_j$. The Jacobian contributes $a^{kd}$ and the squared
determinant contributes $a^{2d}$ by homogeneity. Since $kd+2d=d^2$,
the integral over $h,s$ becomes
\[
 \int_{h^2+s^2<1}(1-h^2-s^2)^{d^2/2}\,dh\,ds
 =\frac{2\pi}{d^2+2}.
\]
For a uniform point $Z$ of the unit $k$-ball we have
\[
 E(Z_i^2)=\frac{1}{k+2}=\frac1d,\qquad
 {\rm Var}(|Z|^2)=\frac{k}{k+4}-\frac{k^2}{(k+2)^2}
 =\frac{4(d-2)}{(d+2)d^2}.
\]
Both identities follow by integrating against the radial density
$kr^{k-1}$. Consider the Gram matrix of $1,Z_1,\ldots,Z_k,|Z|^2$
for the uniform probability measure on the unit ball $B^k$.
By symmetry the coordinate functions form a diagonal block and
are orthogonal to $1$ and $|Z|^2$. The remaining $2\times2$ block
has determinant \({\rm Var}(|Z|^2)\). Expanding the squared determinant
as in the proof of Theorem \ref{density} now gives
\[
 \int_{(B^k)^d}\Delta(z)^2\,dz_1\ldots dz_d
 =d!\kappa_k^d\,d^{-k}{\rm Var}(|Z|^2)
 =\frac{4(d-2)d!\kappa_k^d}{(d+2)d^d}.
\]
The $2$ angular measures have total masses $d\kappa_d$ and
$(d-1)\kappa_{d-1}$. We get a factor of $1/2$ from the choice
of normal, $1/4$ from the squared determinant and $1/2$ from
integrating $R^{-3}$. Hence
\[
 K_d=\frac{d\kappa_d(d-1)\kappa_{d-1}}{16}
       \frac{2\pi}{d^2+2}
       \frac{4(d-2)d!}{(d+2)d^d}
       \left(\frac{\kappa_{d-2}}{\kappa_d}\right)^d .
\]
Use $\kappa_{d-2}/\kappa_d=d/(2\pi)$ and
$\kappa_d\kappa_{d-1}=2^d\pi^{d-1}/d!$ to obtain the formula.
\end{proof}

What changes if we sample the points on the boundary of the ball?
The circumsphere is then a section of the unit sphere, so $R\le1$.

\section{An expanding cloud of bodies}

We now give an example in which the bodies follow Newton's equations
and we can compute the limiting law of the entire path of a zero.
The satellites start on a sphere, so their distribution has no
density with respect to Lebesgue measure on $\mathbb R^d$. We can
nevertheless apply the results of Section 7 directly.

Let $d\ge2$, fix $I=[0,T]$, and take independent uniform points
$P_1,P_2,\ldots$ on the unit sphere of $\mathbb R^d$. For a system
of $N$ bodies put a unit mass at rest at the origin and give the
other bodies equal masses $\varepsilon>0$, positions $P_j$ and
velocities $\sqrt2 P_j$ for $j<N$. Use units in which
\[
 \ddot a_i=\sum_{j\ne i}m_j\frac{a_j-a_i}{|a_j-a_i|^3}.
\]
To follow a zero, we continue a simple equilibrium of the
instantaneous field as the bodies move. The resulting path need
not be the trajectory of a test particle.

\begin{samepage}
\begin{thm}\label{paths}
Almost surely there are thresholds $\eta_N>0$, depending on the sample
and $I$, with the following property. For any choice of satellite
masses $0<\varepsilon_N<\eta_N$, the bodies move without collisions
on $I$ and all $D_{N,d}$ zeros remain finite and simple. As $N\to\infty$,
the empirical distribution of their paths converges weakly on
$C(I,\mathbb C^d)$ to the law of
\[
 t\mapsto h(t)(C+iR\,n),\qquad
 h(t)=\left(1+\frac{3t}{\sqrt2}\right)^{2/3},
\]
where $C$ and $R$ are the center and radius of the circumsphere of
$d$ independent uniform points on the unit sphere, taken in their
affine hyperplane. We choose either unit normal $n$ to this hyperplane
with probability $1/2$.
\end{thm}
\end{samepage}

\begin{proof}
At $\varepsilon=0$ the central mass stays at the origin and the
satellites follow the paths $h(t)P_j$ because $h''=-h^{-2}$,
$h(0)=1$ and $h'(0)=\sqrt2$. For fixed $N$ the minimum separation
over $I$ is almost surely positive. By smooth dependence on the
masses, the solutions for small $\varepsilon>0$ remain collision-free
and converge uniformly to the limiting paths.

The initial positions almost surely satisfy the hypotheses of Section 7.
To check affine independence, add the satellites one at a time.
Each proper affine subspace meets the sphere in a set of surface
measure zero.
For $2\le |S|\le d$, $C_S$ is the projection
of the origin on the affine span of the chosen satellites and is
nonzero by affine independence of the selected points and the origin.
Another point $P$ of the
unit sphere lies on the sphere of center $C_S$ and radius $R_S$
precisely when $P\cdot C_S=|C_S|^2$. For an independent uniform point $P$ this event has probability
zero. Dilation by $h(t)$ preserves all these conditions throughout $I$.

Fix $N$. The simple roots of the rescaled equations in Section 7 at
$\varepsilon=0$ can be chosen continuously in time. Indeed, the
quantities whose roots we take never vanish on the interval. With
the perturbed positions in the equations, apply the implicit function
theorem locally with time as an additional parameter. Finitely many
such neighborhoods cover $I$. Once we label the limiting roots
consistently, uniqueness ensures that the local branches agree on
overlaps. By decreasing $\eta_N$ if necessary, we obtain $D_{N,d}$
distinct simple zeros on the distance cover, and each projected path
stays within $1/N$ of its limiting path in the uniform norm.
We may also arrange that $\eta_N\to0$.

Only a fraction $O_d(1/N)$ of the branches have fewer than $d$
selected satellites for large $N$. For each remaining branch the limiting path
is $h(t)X_S^\pm$. As in Section 7, sampling without replacement
from the empirical distribution of the satellites gives the desired
convergence almost surely, since $x\mapsto h(\cdot)x$ is continuous for the uniform norm.
\end{proof}

The real and imaginary parts of each limiting path lie on the same line.
The distribution below is a case of the spherical
Blaschke-Petkantschin formula of Edelsbrunner and Nikitenko
\cite[Theorem 3]{EN}. See also Akopyan, Edelsbrunner and Nikitenko
\cite[Section 4.1]{AEN}. We include the calculation to make the
normal direction and the exponent explicit.

\begin{prop}
In Theorem \ref{paths} one can write
\[
 C+iR\,n=(H+i\sqrt{1-H^2})n ,
\]
where $n$ is uniform on the sphere and $H$ is independent of it,
with density proportional to $(1-u^2)^{(d^2-2d-1)/2}$ on $-1<u<1$.
For $d=2$ this is the arcsine law, and for $d=3$ the density is
$3(1-u^2)/4$. In every dimension $d\ge2$ the mean squared
distance of the center from the origin is $E(|C|^2)=1/(d^2-2d+2)$.
\end{prop}

\begin{proof}
Write the affine hyperplane as $p\cdot n=u$, with the $2$
orientations weighted equally. Its section of the sphere has center
$un$ and radius $r=\sqrt{1-u^2}$. To compute the density, parametrize
the $d$ sampled points by
\[
 p_j=u n+r\theta_j,\qquad \theta_j\in S^{d-1}\cap n^\perp .
\]
Each affinely independent configuration has exactly $2$ such
representations. We compute the Jacobian by adapting the formula
for integration over affine spans in Schneider and Weil \cite{SW}.

Varying the $\theta_j$ gives the factor $r^{d(d-2)}$ in the
surface element. In the tangent space at $p_j$ the remaining unit
direction is $r n-u\theta_j$. Projection of the derivative in $u$
onto this direction gives $1/r$. For a variation $v$ of $n$ use a
local orthonormal frame parallel at the point, so the variation of
$\theta_j$ is $-(\theta_j\cdot v)n$. The projected derivative is
$-\theta_j\cdot v$. Thus the remaining absolute determinant is
$r^{-1}$ times the absolute determinant with rows $(1,\theta_j^t)$
in a frame of $n^\perp$. Its angular integral is a positive finite
constant independent of $u,n$. For $d=2$ we use counting
measure on the $2$-point sphere. The resulting factor $r^{d(d-2)-1}$
gives the stated density. Finally, $|C|^2=H^2$ has a beta distribution
with parameters $1/2$ and $(d-1)^2/2$, giving the stated mean.
\end{proof}

\section{A tetrahedron and further questions}

With $4$ bodies we can see for the first time how the count changes
when we pass from the plane to space. For the tetrahedron
\[
 (a_1,a_2,a_3,a_4)=(e_1,2e_2,3e_3,0),\qquad
 (m_1,m_2,m_3,m_4)=(1,2,4,8)
\]
the accompanying script verifies the existence of $210$ distinct
equilibria by a direct calculation. We describe the method.
Set $y_4=1$, $A_i=m_i y_i^3$, $s=\sum_i A_i$ and $z=sQ(x)$.
Affine independence implies $s\ne0$, so $x_i=i A_i/s$ for
$i=1,2,3$, where $i$ denotes the integer index. The equations become
\[
 (y_i^2-1)z-i^2y_i^2(2A_i-s)=0,\qquad
 zs=\sum_{j=1}^3 j^2 A_j^2 .
\]
We localize at $s y_1 y_2 y_3$. The squared distances cannot all vanish
because the squared circumradius of the tetrahedron is $14/4$, which
remains nonzero modulo $1009$.

We first work over the field with $1009$ elements. Before localization,
row reduction with weights $(1,1,1,3)$ for $y_1,y_2,y_3,z$ gives a
spanning set of $218$ monomials. The script checks that the
multiplication matrices commute and satisfy the defining equations.
Applying the monomials in these matrices to the vector representing
$1$ verifies linear independence.

Let $T$ denote multiplication by $s y_1 y_2 y_3$. The ranks of
$T,T^2,T^3$ are $211,210,210$, so the stable image has dimension
$210$. On this image multiplication by $y_1$ has a cyclic vector
and a square-free minimal polynomial of degree $210$. Thus the
open chart contains $210$ simple geometric points.

By Hensel's lemma each point lifts over an unramified extension,
giving $210$ distinct solutions in characteristic zero. The lifts
remain simple, so they are isolated points of a scheme of finite
type over $\mathbb Q$. Their coordinates are therefore algebraic.
Embedding the resulting number field into $\mathbb C$ gives $210$
distinct complex equilibria, attaining the bound of Theorem 5.1.

For the same tetrahedron with $4$ equal masses we can also check
the correction in Theorem \ref{simplex}. The quotient now has
dimension $215$ before localization. The successive ranks are
$208,207,207$ and the resulting square-free polynomial has degree
$207$. The $3$ missing equilibria correspond exactly to the $3$
balanced sign classes. Neither computation is needed for the proofs.

We end with $2$ questions. The first concerns motion. In Section 11
one mass dominates all the others. What happens when the masses are
comparable? Suppose we can describe the limiting law of the path of
a typical body. Can we obtain the limiting path of a random zero by
sampling $d$ independent paths from this law, constructing their
circumsphere at each time and choosing the normal continuously?
Already in dimension $3$, a nearly collinear triangle can send the
circumcenter very far away. Even if we know the distribution at each
time, we still have to determine how the branches at different times
fit together.

The second question brings us back to Maxwell. For $N$ random sites
in space, how fast does the number of real equilibria on the
positive-distance sheet grow with $N$? What changes if we give the
masses independent random signs and interpret them as charges?
Changing the signs permutes the distance sheets and preserves the
total complex count. The question is how many real zeros fall on
the particular sheet that describes the physical field.

\end{document}